\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,geometry,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,xcolor,tikz,placeins,needspace,graphicx,hyperref}
\definecolor{navy}{HTML}{143B60}
\definecolor{teal}{HTML}{096861}
\definecolor{rust}{HTML}{A14E24}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=teal,urlcolor=teal,
 pdftitle={Running time lower bounds for approximation schemes for dynamic storage allocation},
 pdfauthor={Klaus Jansen and Tobias M\"omke},pdfsubject={Offline dynamic storage allocation and satisfiability}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\sat}{\mbox{\normalfont 3-SAT}}
\newcommand{\LL}{\lvert I\rvert}
\newcommand{\NP}{\mathrm{NP}}
\newcommand{\QP}{\mathrm{QP}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi: #1}}}
\newcommand{\timebounds}{Theorems~\ref{th:sh}--\ref{th:log}}
\newcommand{\Cacc}{C_{\mathrm{acc}}}
\newcommand{\pref}{\operatorname{pref}}
\title{\vspace{-9mm}\color{navy}Running time lower bounds for approximation schemes\\
for dynamic storage allocation}
\author{Klaus Jansen\\[2pt]\small Kiel University \and
 Tobias M\"omke\\[2pt]\small University of Augsburg}
\date{\small 30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A memory request occupies consecutive addresses and keeps them
throughout its lifetime. Let \(K\) be the largest total demand at any
time. We prove that it is NP-hard to distinguish instances that fit
in height \(K\) from instances that need at least \(K(1+c/\log K)\),
for an absolute constant \(c>0\). A second construction preserves
this gap when each request has height \(O(K/\log^2 K)\).

For \(d=\lceil1/\varepsilon\rceil\), the Satisfiability Hypothesis
excludes a deterministic \((1+\varepsilon)\)-approximation in
\(2^{2^{o(d)}}\LL^{O(1)}\) time. The known upper bound has inner
exponent \(O(d\log(2d))\). We give the precise implication for 3-SAT
and derive bounds under weaker and stronger assumptions. Even for
the six heights \(\{5,6,7,12,24,48\}\) we exclude \(2^{O(d^{2-\eta})}\LL^{O(1)}\) time
for every fixed \(0<\eta<2\) under the same hypothesis.

The reduction uses four requests in a gap between fixed blocks.
The order of replacement makes one index increase and another
decrease, both weakly. Transferring one unit of height tests a
bit. Testing equality at both ends forces the two indices to
agree throughout the intervening computation.
\end{abstract}

\section{Introduction}

A program sometimes needs \(K\) memory cells at once and never needs
more. If the cells of each request may be scattered, \(K\) cells
suffice for integer demands. Release departing cells first, then
assign any free cells to arriving requests. Now require consecutive
cells and keep each starting address fixed. A free cell on one side
of a live block cannot be combined with a free cell on the other
side to meet a request of size two. Can one decide whether a
different assignment of addresses would avoid all such conflicts?

\paragraph{Offline dynamic storage allocation (DSA).}
The instance \(I\) lists \(n\ge1\) requests. Request \(i\) has a
nonempty lifetime \(I_i=[s_i,e_i)\) and a height \(h_i>0\).
Its bottom \(y_i\ge0\) determines its address interval
\([y_i,y_i+h_i)\) throughout \(I_i\). Feasibility means that for
any two different requests \(i,j\),
\[
 I_i\cap I_j\ne\varnothing\quad\Longrightarrow\quad
 [y_i,y_i+h_i)\cap[y_j,y_j+h_j)=\varnothing.
\]
Write \(\OPT(I)\) for the minimum of \(\max_i(y_i+h_i)\).
We call \(\sum_{i:\tau\in I_i}h_i\) the load at time \(\tau\),
and its maximum \(K\) the \emph{peak}. Every packing has height
at least \(K\). Write \(h_{\max}=\max_i h_i\). We call a time
interval with unchanged active set a slot and allow subdivision
of a slot. At a shared endpoint departures precede arrivals.

\paragraph{Integral placements.}
For integral heights, replacing each bottom by \(\lfloor y_i\rfloor\)
preserves disjointness and cannot increase the height. Indeed,
\(y_i+h_i\le y_j\) implies
\(\lfloor y_i\rfloor+h_i\le\lfloor y_j\rfloor\).
Thus integer bottoms suffice for our lower bounds.

\subsection{The gap at the peak}

All logarithms are binary unless another base is displayed.
A Yes instance comes from a satisfiable formula and a No instance
from an unsatisfiable one.

\begin{theorem}[Hardness at the peak]\label{th:main}
There is an absolute constant \(c>0\) and a polynomial-time reduction
from \sat{} to DSA with integer data and peak \(K\ge2\) such that
\[
\begin{array}{ll}
 F\text{ is satisfiable} &\Longrightarrow\ \OPT(I)=K,\\[2pt]
 F\text{ is unsatisfiable}&\Longrightarrow\
 \OPT(I)\ge K(1+c/\log K).
\end{array}
\]
The basic construction uses \(O(\log K)\) distinct heights and
\(h_{\max}=O(K/\log K)\). Even before any additional requests are
used to make the load constant, all heights and endpoints are
\(O(n)\) and \(n=\Theta(K)\). We can also require the load to equal
\(K\) in every slot while preserving the upper bounds on heights,
endpoints and the number of different heights.
\end{theorem}

This is an unconditional NP-hardness statement. In a separate
construction, Theorem~\ref{th:small} reduces the maximum height
to \(O(K/\log^2 K)\). The proof in Appendix~\ref{app:ceiling}
shows that the order \(1/\log K\) of the relative gap is best
possible for the basic construction, even if the tests in its
last part are replaced by arbitrary requests within the stated
size and load limits.

\paragraph{Why the size of the gap matters.}
For heights one and two, Stockmeyer's proof in
\cite[Appendix~A]{stock} already gives NP-completeness of deciding
whether the peak suffices, even at constant load. Here \(\OPT(I)\le2n\).
An approximation with \(\varepsilon=1/(4n)\) has additive error
at most \(1/2\), so flooring recovers an optimum. This excludes
a fully polynomial-time approximation scheme (FPTAS) unless
\(\mathrm P=\NP\). An FPTAS must be polynomial in both the
input length and \(1/\varepsilon\).

To distinguish a difference of one unit at peak \(K\) by the
approximation guarantee alone, one needs \(\varepsilon K<1\).
Our reduction lets us take \(1/\varepsilon\) of order \(\log K\).
This change of scale is decisive for a scheme whose running
time can grow very rapidly with \(1/\varepsilon\).

\subsection{Running time and the main consequence}

For rational \(0<\varepsilon\le1\) let \(d=\lceil1/\varepsilon\rceil\).
The input data are rational. Write \(\LL\) for the binary length
of the input including the accuracy when supplied. An efficient
polynomial-time approximation scheme (EPTAS) is a single algorithm
that, given \(I\) and \(\varepsilon\), returns a feasible packing of
height at most \((1+\varepsilon)\OPT(I)\) in time \(f(d)\LL^{O(1)}\).
The degree of the polynomial and its multiplicative constant
are independent of \(d\). We count bit operations. All lower bounds
on algorithms use this uniform convention and are deterministic
unless we explicitly change the hypothesis to a randomized one.
Deterministic hypotheses alone give no exclusion here for
randomized schemes.

Let \(F\) be a \sat{} formula with \(v\) variables and \(m_F\) clauses.
Count only variables that occur. Write \(S=v+m_F\ge2\) for its
size parameter and \(|F|\) for its binary length.
We use the size formulation of the Satisfiability Hypothesis
(SH) of Stearns and Hunt~\cite{sh}. For every fixed \(0<\delta<1\),
no deterministic algorithm decides \sat{} in time
\(2^{O(S^{1-\delta})}|F|^{O(1)}\). The equivalence with Weak ETH,
which uses \(v\) in place of \(S\), is proved in the preprint of
the MIT Hardness Group et al.~\cite[Lemma~2.1 and Theorem~2.4]{mit}.
Our proofs use the stated size formulation directly.

\begin{theorem}[Main running time bound]\label{th:sh}
Assume SH. There is an absolute \(\rho>0\) such that, writing
\(X(d)=2^{\rho d}\), for every fixed \(0<\delta<1\) no deterministic
\((1+\varepsilon)\)-approximation for DSA runs in time
\[
 2^{O(X(d)^{1-\delta})}\LL^{O(1)} .
\]
In particular, \(2^{2^{o(d)}}\LL^{O(1)}\) time is impossible.
\end{theorem}

\paragraph{How close is the upper bound?}
Jansen and M\"omke~\cite[Theorem~1]{jm} give an EPTAS with
running time \(2^{2^{O(d\log(2d))}}\LL^{O(1)}\). Writing the
parameter factor as \(2^{2^{g(d)}}\) makes the comparison simple.
The upper bound permits \(g(d)=O(d\log(2d))\). Under SH the
theorem excludes every \(g(d)=o(d)\). A logarithmic factor in
the inner exponent remains open. On the class of integral
instances with \(K\le2^d\), even an exact search achieves
\(g(d)=O(d)\) by Proposition~\ref{prop:exact}. The hard instances
with the accuracies used in our reduction belong to this class.

\begin{theorem}[One hard exponent suffices]\label{th:weak}
Suppose there is some fixed \(0<\kappa<1\) for which \sat{}
has no deterministic algorithm taking
\(2^{O(S^\kappa)}|F|^{O(1)}\) time. Then DSA has no deterministic
\((1+\varepsilon)\)-approximation taking
\(2^{2^{o(d)}}\LL^{O(1)}\) time.
\end{theorem}

This hypothesis requires just one exponent. SH requires the
exclusion for every exponent strictly between zero and one.

\subsection{Two further hypotheses}

Let \(\QP\) denote deterministic time \(2^{(\log N)^{O(1)}}\) on
inputs of length \(N\). The next conclusion needs only the assumption
that some problem in \(\NP\) lies outside this class.

\begin{theorem}[Quasipolynomial time]\label{th:qp}
Assume \(\NP\not\subseteq\QP\). For every fixed \(\lambda\ge1\),
there is no single deterministic algorithm that, for every \(I\)
and rational \(\varepsilon\in(0,1]\), returns a
\((1+\varepsilon)\)-approximate packing in time
\[
 2^{O(d^\lambda)}\LL^{O(1)}
\]
with polynomial degree independent of \(\varepsilon\).
\end{theorem}

For a fixed \(a>0\), write \(H_a\) for the assumption that no
deterministic algorithm decides \sat{} in time
\(2^{o(S/(\log S)^a)}|F|^{O(1)}\). Each \(H_a\) implies SH,
since \(S^{1-\delta}=o(S/(\log S)^a)\) for every fixed \(\delta>0\).

\begin{theorem}[Logarithmic factors]\label{th:log}
If \(H_a\) holds, no deterministic \((1+\varepsilon)\)-approximation
for DSA runs in time
\[
 2^{o(X(d)/d^a)}\LL^{O(1)}
\]
with the same \(\rho\) and \(X(d)\) as in Theorem~\ref{th:sh}.
In particular, \(H_1\) excludes \(2^{o(2^{\rho d}/d)}\LL^{O(1)}\).
\end{theorem}

The proof gives \(c=\gamma/15120\), where \(\gamma\) is the constant
in Lemma~\ref{lem:gap}. Choose any integer \(\Cacc>\max\{2,2/c\}\) using the gap constant
of Theorem~\ref{th:main}, and set \(\rho=1/\Cacc\). This choice
depends only on the reduction. It is independent
of \(a\) and \(\delta\). For this fixed choice,
\(X(d)^{1-\delta}/(X(d)/d^a)=d^a2^{-\delta\rho d}\to0\).
Theorems~\ref{th:sh}--\ref{th:log} hold under all restrictions
of Theorem~\ref{th:main}, with \(K\le2^d\).

\paragraph{Logical status of the assumptions.}
Theorems~\ref{th:sh}--\ref{th:log} are implications. No SAT
upper bound is a premise in their proofs. In particular the
classical Exponential Time Hypothesis (ETH)~\cite{ip} excludes
a \(2^{o(v)}|F|^{O(1)}\) algorithm. If assumed, it implies Weak
ETH. Thus ETH also excludes \(2^{2^{o(d)}}\LL^{O(1)}\) time and
gives the full conclusion of Theorem~\ref{th:sh}. We use SH
directly.

For context, the unrefereed preprint by Claude~\cite[Theorem~1]{satfast}
reports deterministic bounds \(2^{o(v)}|F|^{O(1)}\) and
\(2^{O(m_F/\sqrt{\log m_F})}|F|^{O(1)}\) for \sat{}.
The first would refute classical ETH. The second would rule out
\(H_a\) for \(0<a<1/2\), since \(v\le3m_F\) and
\((\log S)^{a-1/2}\to0\). At \(a=1/2\) that big-\(O\) bound alone
does not give a little-\(o\) improvement. Thus the range of
interest in light of this report is \(a\ge1/2\). The proof of
the transfer is valid for any fixed \(a>0\) under its explicit
hypothesis. Without the reported clause bound we leave the
status of \(H_a\) for \(0<a<1/2\) open here.
\clearpage
\subsection{The reduction in one picture}\label{sec:picture}

Read Figure~\ref{fig:whole} from left to right. At the end
of the first part, called the prefix, \(m\) red and \(m-1\) blue
requests are present. All have height \(B\). The red requests
depart together. The blue ones stay where they are. In the
intended arrangement this leaves \(m\) separate intervals of
length \(B\), called rooms. A second list of requests, the suffix,
starts at this very event. The construction fixes heights and
lifetimes only. In particular no request is assigned to a room
as part of the input.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=.9cm,y=.46cm,font=\small]
\newcommand{\spanblock}[6]{\draw[draw=#5,fill=#5!10,line width=.55pt]
 (#1,#2) rectangle (#3,#4);
 \node[text=#5] at ({(#1+#3)/2},{(#2+#4)/2}) {#6};}
\spanblock{0}{0}{2.25}{3}{navy}{head}
\spanblock{0}{3}{2.25}{9}{navy}{waiting}
\spanblock{2.25}{0}{3.8}{9}{navy}{\rotatebox{90}{merged request}}
\spanblock{3.8}{0}{6.05}{3}{rust}{red}
\spanblock{3.8}{3}{6.05}{6}{teal}{blue}
\spanblock{3.8}{6}{6.05}{9}{rust}{red}
\foreach \y in {0,2,4,6,8}{
 \spanblock{6.05}{\y}{8.25}{\y+1}{rust}{red}
 \draw[fill=navy!5,draw=navy] (8.25,\y) rectangle (15.25,\y+1);
 \foreach \z in {.25,.5,.75}{\draw[navy!75,line width=.4pt] (8.25,\y+\z)--(11.25,\y+\z);}
 \node[navy] at (13.25,\y+.5) {room \pgfmathparse{int(\y/2+1)}\pgfmathresult};
}
\foreach \y in {1,3,5,7}{\spanblock{6.05}{\y}{15.25}{\y+1}{teal}{continuing blue request}}
\draw[densely dashed,navy,thick] (8.25,-.35)--(8.25,9.35);
\draw[->,navy] (-.45,0)--(-.45,9.45) node[midway,above,rotate=90]{address};
\draw[->,navy] (0,-.55)--(15.45,-.55);
\node[navy] at (4.1,-1.2) {prefix};
\node[navy] at (11.85,-1.2) {suffix with \(56L+12\) checkpoints};
\node[navy] at (8.25,9.95) {red requests depart and tests begin};
\end{tikzpicture}
\caption{An intended placement for \(m=5\). The first columns
show selected stages of the divisions. Each group of four thin
bands represents the four requests of a room at normal heights.
Time is compressed. The constant blue bands separate the rooms
for the entire suffix.}
\label{fig:whole}
\end{figure}

\paragraph{What information goes into one room?}
The source problem asks for a matching among \(m\) triples, each
with one element from each of three sets of size \(q\). A matching
uses no element twice. Let \(\nu(T)\) be the largest matching size.
In the intended packing a room represents a triple. Two of its four requests specify
the triple's index, called its rank. The other two help answer
two questions. Which value does the triple have in the coordinate
being tested? Was this triple selected for the matching?

\paragraph{What must an arbitrary packing reveal?}
Write \(L=\lceil\log m\rceil\). The basic construction has
\(K=\Theta(mL)\). Consider an integer packing using \(D\) extra units.
When \(D\) is small, all but at most \(2D\) intended rooms have the
right length. Of the \(m\) intended rooms let \(G\) have the right
length and pass the initial load and subsequent count tests.
We call these rooms regular. Lemma~\ref{lem:gap} gives a
constant \(\gamma>0\) such that in a No instance every
matching falls short of size \(q\) by at least \(\gamma m\).
The three estimates we need are
\[
 \underbrace{\gamma m\le q-\nu(T)}_{\text{source gap}}
 \quad\underbrace{\vphantom{\gamma m}\le m-G}_{\text{read a matching}}
 \quad\underbrace{\vphantom{\gamma m}\le9D}_{\text{count losses}} .
\]
Thus \(D\) is at least a constant times \(m\). Dividing by \(K\)
gives a relative loss of order at least \(1/L\). If \(D\) is too
large for the room argument, the desired bound already holds.

\clearpage
\subsection{Reading guide and notation}\label{sec:guide}

We assume familiarity with polynomial-time reductions, Boolean
formulas, binary representations and asymptotic notation. We
state the precise gap form of the PCP theorem that we use. No
knowledge of its proof or of previous DSA algorithms is needed.

\paragraph{A first reading.}
For the running times, begin with Section~\ref{sec:time} and
use Theorem~\ref{th:main} there as a given fact. For the
combinatorial proof, read Section~\ref{sec:source}, then the
statement of Lemma~\ref{lem:space}. It is possible to assume
the rooms have already been built and go straight to
Sections~\ref{sec:rooms} and~\ref{sec:verification}. Return
to Section~\ref{sec:prefix} for the construction of the rooms
before combining the two parts in Section~\ref{sec:end}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{.225\linewidth}p{.72\linewidth}@{}}
\toprule
Symbol & Meaning in the basic construction\\
\midrule
\(I,n,\LL\) & DSA instance, number of requests and binary input length\\
\(K,D,h_{\max}\) & Peak load, extra height above the peak and largest height\\
\(\varepsilon,d\) & Relative error and \(\lceil1/\varepsilon\rceil\)\\
\(v,m_F,S\) & Variables, clauses and \(S=v+m_F\) in the input formula\\
\(\Cacc,\rho\) & Accuracy multiplier and its reciprocal\\
\(M,p\) & Number of clauses after the PCP reduction and its fixed logarithmic exponent\\
\(T,m,q\) & List of triples, its length, and size of each coordinate set\\
\(\nu(T),\gamma\) & Maximum matching size and constant in the No case\\
\(L\) & Number of bits \(\lceil\log m\rceil\) in a rank\\
\(U,B,b\) & Normal height \(210L\), room height \(4U\) and division scale \(B/7\)\\
\(\ell,z,r,w\) & Final level, starting level, initial alternating length \(r=3^z\) and initial head height \(K/r\)\\
\(a_i\) & Height unit in division round \(i\), equal to \(b3^{\ell-i-1}\)\\
\(u_i,e_i,\Phi_i\) & Unlisted parents, exposed ends and \(u_i+3e_i\)\\
\(R,G\) & Intended rooms lost to incorrect lengths, and regular rooms\\
\(T^-,T^+\) & Roles encoding the same triple rank in opposite orders\\
\(C^+,C^-\) & Roles encoding a rank in the current coordinate list\\
\(g,s,W_g(s)\) & Coordinate, position and value at that position\\
\(\chi(s)\) & Selection class, equal to zero on the distinguished positions\\
\(\pref_j(x)\) & Number represented by the first \(j\) bits of \(x\)\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Further results.}
Section~\ref{sec:round} summarizes what changes for copies of a
path, smaller requests and fixed sets of heights. The proofs
of the basic gap and its running time consequences are complete
before the appendices. Appendix~\ref{app:ceiling} gives the limitation of
the prefix. Appendix~\ref{app:grid} uses rows and columns to
isolate many parents, and proves the case of six fixed heights.
Appendices~\ref{app:arity} and~\ref{app:constant} use this array
in two different ways. Appendix~\ref{app:checks} describes the
supplementary programs.

\subsection{Related results}
\paragraph{Approximation and peak load.}
Buchsbaum, Karloff, Kenyon, Reingold and Thorup~\cite{load}
gave a polynomial-time \((2+\varepsilon)\)-approximation for each
fixed \(\varepsilon>0\). For maximum height \(h_{\max}\) they also
bounded the optimum by \(K(1+O((h_{\max}/K)^{1/7}))\) and constructed
families with optimum strictly above the load. For \(x=h_{\max}/K\), the bounds on the relative
excess were subsequently improved to
\(O(x^{1/4}\sqrt{\log(2/x)})\) in~\cite{jq} and
\(O((x\log^4(2/x))^{3/11})\) in~\cite{jm}.
The basic construction has \(x=\Theta(1/\log K)\).
In Theorem~\ref{th:small} we obtain the same order of the gap
for \(x=\Theta(1/\log^2 K)\).

\paragraph{From quasipolynomial to polynomial time.}
For unrestricted lifetimes and rational heights, Jansen~\cite{jq}
gave a deterministic quasipolynomial-time approximation scheme.
For \(k=1/\varepsilon\) and sufficiently large \(n\), its running time is
\[
  \LL^{O(1)}n^{O(f(k)\log\log n)},\qquad
  f(k)\le 2^{O(k)}k^{3k}\log^{7k}(2k).
\]
Even after fixing the accuracy, the exponent of \(n\) in this bound
grows with \(n\). An EPTAS removes that dependence.

We obtained an EPTAS for unrestricted DSA independently and in
parallel with Raman~\cite{raman}. Our original algorithm used a different
decomposition of time. In the later refinement~\cite[Section~3]{jm}
we used Raman's marking rule to release space occupied by long
requests. This refinement reuses the same address grids at different
depths of the decomposition.

\section{From the gap to the running time}\label{sec:time}

Suppose for now that Theorem~\ref{th:main} holds. Imagine that an
approximation algorithm is available and that we want to use it
to decide whether a formula is satisfiable. We know the peak \(K\)
by summing the active heights at each event. The largest height
the algorithm may return in a Yes instance is \((1+\varepsilon)K\).
The smallest possible height in a No instance is at least
\((1+c/\log K)K\). Hence it suffices to choose
\(\varepsilon<c/\log K\). Equality would leave the two intervals
touching, so the strict inequality matters.

We will choose the accuracy from the formula size alone. This
will allow us to express the running time of the resulting decision
algorithm directly in that size. We use the gap and a bound on the size of the
construction. Their proofs in
Section~\ref{sec:end} use none of the arguments of this section.

\subsection{One choice of accuracy}

Given a formula \(F\), rename its variables consecutively.
It then has \(O(S\log S)\) bits, where \(S\) counts variables
and clauses. We will use the size estimate
\(K=O(S(\log S)^{p+1})\) for a fixed integer \(p\ge0\), proved
in Section~\ref{sec:end}. In particular \(K\le S^2\) for all
sufficiently large \(S\). We can solve formulas below a fixed
size by enumeration. The output has polynomial length in \(S\).

Recall the positive gap constant \(c\) of Theorem~\ref{th:main}.
Choose an integer \(\Cacc>\max\{2,2/c\}\) and set
\begin{equation}\label{eq:acc}
 \tau_S=\lceil\log S\rceil,\qquad d=\Cacc \tau_S,\qquad
 \varepsilon=1/d,\qquad \rho=1/\Cacc .
\end{equation}
The integer \(\tau_S\) is the bit length of \(S-1\). The denominator \(d\)
has \(O(\log\log S)\) bits, so \(\LL=S^{O(1)}\) including the accuracy.
Moreover \(\log K\le 2\log S\le \Cacc \tau_S=d\), so \(K\le2^d\).

\begin{lemma}[Decision by one call]\label{lem:call}
For all sufficiently large \(S\) and the choice in \eqref{eq:acc},
the height of any
\((1+\varepsilon)\)-approximate packing is at most \((1+1/d)K\)
if and only if \(F\) is satisfiable.
\end{lemma}
\begin{proof}
If \(F\) is satisfiable, the optimum equals \(K\), so the approximation
guarantee gives the assertion. If \(F\) is unsatisfiable, then
\[
  \frac1d=\frac{1}{\Cacc \tau_S}
       \le \frac{1}{\Cacc\log S}
       <  \frac{c}{2\log S}
       \le\frac{c}{\log K}.
\]
The three comparisons use \(\tau_S\ge\log S\), \(\Cacc>2/c\) and
\(\log K\le 2\log S\), respectively. By Theorem~\ref{th:main}
every feasible packing exceeds the threshold.
\end{proof}

The algorithm compares a returned height with a known rational
number. It never needs the optimum or a proposed matching. The
same argument applies to a value estimate \(Z_{\rm out}\) satisfying
\(\OPT(I)\le Z_{\rm out}\le(1+\varepsilon)\OPT(I)\).

\paragraph{Reading the answer in the bit model.}
For each bottom \(y_i=p_i/q_i\) with \(q_i>0\) the comparison is
\(d p_i\le ((d+1)K-dh_i)q_i\). The multipliers have \(O(\log S)\)
bits. Ordinary binary multiplication thus takes time linear in
the output length times a polynomial in \(S\). The output length
itself is bounded by the running time of the call. Consequently
these comparisons preserve the parameter bounds below.

\subsection{Transferring the exponents}

To keep track of the logarithmic factor, recall
that \(X(d)=2^{\rho d}\). The choice in \eqref{eq:acc} gives
\begin{equation}\label{eq:transfer}
    X(d)=2^{\tau_S},\qquad S\le X(d)<2S,\qquad
    d^a=\Cacc^a \tau_S^a .
\end{equation}
For example, if \(S=1000\), then \(\tau_S=10\), \(d=10\Cacc\) and
\(X(d)=1024\). In the case \(a=1\), dividing \(X(d)\) by \(d\)
divides \(1024\) by \(10\Cacc\). This is how the logarithmic divisor
in the formula size reappears in the approximation parameter.

The use of the original formula size in \eqref{eq:acc} matters.
Using the number of clauses after the PCP step instead could
introduce a power of \(\log S\) into \eqref{eq:transfer}.

\begin{proof}[Proof of Theorem~\ref{th:sh}]
Fix \(0<\delta<1\). If the approximation took
\(2^{O(X(d)^{1-\delta})}\LL^{O(1)}\) time, then by
\eqref{eq:transfer} its exponent would satisfy
\(X(d)^{1-\delta}<(2S)^{1-\delta}\). Lemma~\ref{lem:call}
would decide \sat{} in \(2^{O(S^{1-\delta})}|F|^{O(1)}\) time.
This contradicts SH.

For the last statement take \(\delta=1/2\). Every function
\(g(d)=o(d)\) satisfies \(g(d)\le(\rho/2)d\) for all
sufficiently large \(d\). Hence
\(2^{g(d)}\le X(d)^{1/2}\). The preceding exclusion applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:weak}]
If a scheme took \(2^{2^{o(d)}}\LL^{O(1)}\) time, then the exponent
of the outer power of two in our call would be
\[
 2^{o(d)}=2^{o(\log S)}=S^{o(1)} .
\]
For the particular \(\kappa\) in the hypothesis, this is at most
\(S^\kappa\) for all sufficiently large \(S\). This contradicts
the assumed hardness of \sat{} by Lemma~\ref{lem:call}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:qp}]
Suppose the parameter factor is at most \(2^{O(d^\lambda)}\) for some
fixed \(\lambda\ge1\). Since \(d=O(\log S)\), Lemma~\ref{lem:call}
would give a deterministic algorithm for \sat{} taking
\(2^{O((\log S)^\lambda)}|F|^{O(1)}\) time. This is quasipolynomial in
\(|F|\) because we can discard unused variables. Every problem in
\(\NP\) reduces to \sat{} in polynomial time. Replacing the input
length by a polynomial changes its logarithm by at most a constant
factor for sufficiently large inputs. Thus \(\NP\subseteq\QP\),
as claimed in the contrapositive.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:log}]
For \(S\ge2\) we have \(\log S\le \tau_S\le 2\log S\). Substituting
\eqref{eq:transfer} gives
\[
 \frac{S}{(2\Cacc)^a(\log S)^a}
 \ \le\ \frac{X(d)}{d^a}
 \ =\ \frac{2^{\tau_S}}{\Cacc^a \tau_S^a}
 \ <\ \frac{2S}{\Cacc^a(\log S)^a}.
\]
Since \(d\) tends to infinity with \(S\), an exponent
\(o(X(d)/d^a)\) becomes \(o(S/(\log S)^a)\). The polynomial
cost of the reduction and the factor \(\LL^{O(1)}\) are absorbed
in \(|F|^{O(1)}\). Lemma~\ref{lem:call} would therefore contradict
\(H_a\). Setting \(a=1\) gives the stated divisor \(d\).
\end{proof}

\paragraph{Two variants.}
If \(H_a\) is assumed for some unspecified fixed \(a\), the bound
still rules out \(2^{2^{\rho d-\omega(\log d)}}\LL^{O(1)}\).
Indeed, subtracting \(a\log d\) from the inner exponent
divides \(X(d)\) by \(d^a\). A subtraction of \(\omega(\log d)\)
saves more than any fixed power of \(d\).

Suppose instead the logarithmic hypothesis excludes time
\(2^{o(v/(\log v)^a)}|F|^{O(1)}\) in the original number of
variables \(v\). Remove repeated clauses and tautologies and
handle trivial cases directly. There are \(O(v^3)\) possible
clauses of width at most three. The new size is \(S'=O(v^3)\),
so \(K=O(v^3(\log v)^{p+1})\le v^4\) for large \(v\). Take an
integer \(C_v>\max\{4,4/c\}\) and \(d=C_v\lceil\log v\rceil\).
We now have
\[
 \log K\le4\log v\le d,\qquad
 \frac1d<\frac{c}{4\log v}\le\frac{c}{\log K},
 \qquad v\le 2^{d/C_v}<2v.
\]
Thus Lemma~\ref{lem:call} and the proof with logarithmic factors
apply with \(\rho=1/C_v\) and \(v\) in place of \(S\). The length of
the reduced instance is polynomial in \(v\).

\paragraph{Randomized schemes.}
The reduction is deterministic. If a scheme succeeds with
probability at least \(2/3\) on every input, the decision by one
call succeeds with at least the same probability. One may return
an arbitrary answer for malformed output. The same worst-case
time exclusions follow if the corresponding SAT hypothesis
excludes bounded-error randomized algorithms. For
Theorem~\ref{th:qp} the corresponding assumption is that some
problem in \(\NP\) has no bounded-error randomized algorithm in
quasipolynomial time.

\paragraph{A bound in terms of the peak itself.}
The size estimate also gives a direct lower bound without the
accuracy parameter. Under SH, for any fixed \(0<\delta<1\), even
the promise problem in Theorem~\ref{th:main} has no deterministic
\(2^{O(K^{1-\delta})}\LL^{O(1)}\) algorithm. Indeed,
\(K^{1-\delta}=O(S^{1-\delta/2})\) since a fixed power of \(\log S\)
is eventually smaller than \(S^{\delta/2}\).
Under \(H_a\) the corresponding exclusion is
\[
             2^{o(K/(\log K)^{p+1+a})}\LL^{O(1)} .
\]
For \(K\le\sqrt S\) the fraction is at most \(\sqrt S\).
For \(K>\sqrt S\) use \(\log K>(\log S)/2\) in the denominator
and the size estimate in the numerator. In either case it is
\(O(S/(\log S)^a)\). A little-\(o\) bound transfers because the
exponent is bounded on every fixed finite range of \(K\).
Appendix~\ref{app:constant} removes one logarithm from this
divisor by reducing the peak to \(O(S(\log S)^p)\).

\subsection{An exact comparison on the hard instances}

The accuracy in the reduction gives \(K\le 2^{d}\). We show
how much time suffices on the entire class defined by this inequality.
This also explains the role of the height bound.

\begin{proposition}\label{prop:exact}
For positive integral heights there is an exact algorithm for DSA
using \(2^{O(K\log(2K))}\LL^{O(1)}\) bit operations. On instances with
\(K\le 2^{d}\) its running time is \(2^{2^{O(d)}}\LL^{O(1)}\).
\end{proposition}
\begin{proof}
At most \(K\) requests are active together and each has height at
most \(K\). Process the requests by start time, assigning each one
to a free band of height \(K\) among \(K\) such bands. At least one
band is free since at most \(K-1\) other requests are then active.
This gives a packing of height \(K^2\). By flooring, we need test
only integer targets \(H=K,\ldots,K^2\).

For a fixed \(H\) process all distinct endpoints in time order.
A state is a vector of integer bottoms of the active requests
in a fixed order of their names. Keep only vectors whose address
intervals are disjoint and contained in \([0,H)\). Starting with
the empty vector, mark a vector reachable if it agrees with a
reachable vector from the preceding slot on all continuing
requests. This is necessary because addresses are fixed. It is
sufficient because departed requests impose no further constraints
and all new ones are checked in the current vector. Induction
over the slots proves the test. Predecessor pointers recover
the packing for the first successful target.

There are at most \(H^K\) states per slot. Testing all pairs of
successive states costs at most \(H^{2K}\) comparisons per slot.
Each comparison takes polynomial time in \(\LL\), because there
are at most \(n\) entries in the vector and each entry uses
\(O(\log(2K))\) bits. There are at most \(2n\) event times.
Using \(H\le K^2\) and at most \(K^2\) targets gives a total of at most
\(K^2(K^2)^{2K}\LL^{O(1)}\) bit operations. Finally
\(K\log(2K)\le 2^{d}(1+d)=2^{O(d)}\) on the
stated class.
\end{proof}

On the hard inputs before the optional filling step we can improve
this exact bound to \(2^{O(K)}\LL^{O(1)}\). Every request there has
height \(\Omega(\log K)\) by Section~\ref{sec:end}. At most
\(O(K/\log K)\) requests are active together, so the state count
for \(H\le K^2\) is \((K^2)^{O(K/\log K)}=2^{O(K)}\).

\section{A matching problem with a gap}\label{sec:source}

Hardness of approximation for bounded three-dimensional
matching was studied by Kann~\cite{kann}. Petrank~\cite{pet}
studied where the gap occurs, including for three-dimensional
matching. Here we need a perfect matching in the Yes case,
a loss proportional to the number of triples after padding
in the No case, and explicit control of the size. We give
the conversion to triples in full. We use only the following standard form
of the PCP theorem of Dinur~\cite{dinur}, stated
in~\cite[Theorem~2.4]{man}.

\paragraph{Why start with a gap?}
A single missing triple would be too small a loss for our
application. For example, a matching of size \(q-1\) might be
recovered from a packing with just one extra unit of height.
We therefore start with formulas for which \emph{every} assignment
in the No case leaves a constant fraction of the clauses false.
The PCP theorem (the theorem on probabilistically checkable
proofs) provides exactly this property in the form below.

\paragraph{The starting problem.}
There are absolute constants \(\beta>0\) and \(b_0\) and a polynomial-time
map from \(F\) to a formula with \(M=O(S(\log S)^p)\) clauses for
a fixed integer \(p\ge0\). If \(F\) is satisfiable,
the new formula is satisfiable. Otherwise every assignment violates
at least \(\beta M\) clauses. Each clause has three literal positions
and a variable occurs in at most \(b_0\) positions in the formula.
The version with clauses of width at most three and a bound on the
number of clauses per variable suffices. Repeat literals in shorter
clauses and multiply the bound by three. We may assume \(M\ge1\)
and omit unused variables. Trivial formulas can be replaced by a
single satisfiable clause or a contradictory pair, decreasing
\(\beta\) if necessary.

\paragraph{Three-dimensional matching.}
We are given a list \(T\) of \(m\) triples, each with one coordinate
in each of three disjoint sets of size \(q\). A matching consists
of triples no two of which agree in any coordinate. Let \(\nu(T)\)
be the maximum size. A matching of size \(q\) is perfect.

Number the triples from \(0\) to \(m-1\) and the elements of each
set from \(0\) to \(q-1\). Write \(v_g(i)\) for coordinate \(g\) of
triple \(i\), and \(a_g(x)\) for the number of triples with
\(v_g(i)=x\). The special number of triples in the next lemma will
let us divide the memory into three parts at each of several
successive steps.

\begin{lemma}\label{lem:gap}
There is a rational constant \(\gamma>0\) and a polynomial-time
construction of \(T\) from \(F\) such that
\[
  \nu(T)=q\ \text{if \(F\) is satisfiable},\qquad
  \nu(T)\le q-\gamma m\ \text{otherwise}.
\]
It satisfies \(1\le a_g(x)\le 6\) for each \(g,x\), and
\(m=(3^\ell+1)/2\) for a positive integer \(\ell\).
\end{lemma}
\begin{proof}
\emph{Step 1. Represent one truth value at all occurrences of a variable.}
Work with the \(M\) clauses from the PCP theorem. For each of the
\(3M\) literal occurrences \(i\) create two elements \(x_{i,0},x_{i,1}\)
of the first set, an element \(y_i\) of the second and an element
\(z_i\) of the third. Order the occurrences of each variable
cyclically and let \(i^+\) be the next occurrence in its cycle.
Insert the two triples
\[
          (x_{i,0},y_i,z_i),\qquad (x_{i,1},y_i,z_{i^+}).
\]
Using the first choice throughout a cycle represents zero.
Using the second throughout represents one. In either case
value \(\xi\) leaves \(x_{i,1-\xi}\) free. Conversely, if all \(y_i\)
of the cycle are matched, the choices agree. A second choice
at \(i\) uses \(z_{i^+}\), so it forces a second choice at \(i^+\).
Following the cycle proves the assertion, including cycles of
length one.

\emph{Step 2. Represent a clause.}
Create three fresh pairs for each clause. A pair consists of one
element of the second set and one of the third. Each allowed
completion of a pair by an element of the first set is a triple
of the input. The first pair has three completions, one per
literal position \(i\). Use \(x_{i,0}\) for a positive literal and
\(x_{i,1}\) for a negative literal. When the cycles represent an
assignment, this particular element is free exactly when that
literal is true. Either remaining pair can be completed by any
of the six first-set elements for the clause.

Before padding there are \(6M\) elements in each set and
\(6M+3M+12M=21M\) triples. Every element occurs at least once.
A first-set element occurs in one cycle triple and at most
three clause triples. The degrees in the other two sets
are at most six.

\emph{Example.}
Take a clause with literals \(u,\neg v,w\) in positions \(i,j,k\)
and values \(u=1,v=1,w=0\). The three cycles leave
\(x_{i,0},x_{j,0},x_{k,1}\) free. The first pair can use
\(x_{i,0},x_{j,1}\) or \(x_{k,0}\). Its only free choice is
\(x_{i,0}\), corresponding to the one true literal \(u\).
The two other pairs can use \(x_{j,0}\) and \(x_{k,1}\) in either
order. If all three literals were false, the first pair would
have no free choice.

\emph{Step 3. Prove the two implications.}
A satisfying assignment matches the cycles. In each clause use
a true literal for the first pair and the remaining two free
elements for the other pairs. This is a perfect matching.

Conversely, suppose a matching has size \(6M-\mu\). Exactly \(\mu\)
elements of the second set are unmatched. At most \(\mu\) variables
have any unmatched \(y_i\). Give these variables arbitrary values
and use the cycle choices for the others. At most \(b_0 \mu\) clauses
contain an exceptional variable. At most \(\mu\) clauses have their
first pair unmatched, since each such pair uses a distinct
second-set element. In every remaining clause the first pair
was completed by an element left free by the cycle choices,
so that clause is true. If \(F\) is unsatisfiable, this proves
\(\beta M\le b_0 \mu+\mu\). We may count the same false clause twice
in this estimate because we need an upper bound on the number
of false clauses. Rearranging gives \(\mu\ge\beta M/(b_0+1)\) for
every matching, including a largest one.

\emph{Step 4. Pad the list.}
Before padding a deficit of \(\mu\) is a loss out of \(6M\),
whereas our later estimate uses the final number of triples.
We must therefore keep the padding small.
Let \(m\) be the first number \((3^\ell+1)/2\) at least \(21M\).
Consecutive such numbers satisfy \(m_{\ell}=3m_{\ell-1}-1\),
so \(m\le 63M\). Add \(m-21M\) isolated triples, each using three
new elements appearing nowhere else. Each addition increases
both the set size and the maximum matching size by one. Hence
in the No case
\[
 q-\nu(T)\ \ge\ \frac{\beta M}{b_0+1}
        \ \ge\ \frac{\beta m}{63(b_0+1)} .
\]
Choose any rational \(\gamma\) in \((0,\beta/(63(b_0+1))]\).
For instance, at \(M=1\) the first admissible size above \(21\)
is \(41\). Adding \(20\) isolated triples changes the target size
from \(6\) to \(26\). A matching short by one triple before padding
is still short by one after all \(20\) new triples are added.
\end{proof}

\subsection{Plan of the storage instance}\label{sec:plan}

Fix the output of Lemma~\ref{lem:gap} and put
\begin{equation}\label{eq:dimensions}
\begin{aligned}
 L&=\lceil\log m\rceil, & U&=210L,\\
 B&=4U=840L, & K&=(2m-1)B=3^\ell B .
\end{aligned}
\end{equation}
We will use two simple properties of \(B\). First, \(B=7b\) with
\(b=120L\). This lets us use the divisions of space in
Section~\ref{sec:prefix}. Second, \(B=4U\).
Four requests of height \(U\) fill a room of height \(B\).
During our tests the heights will be \(U-1,U,U+1\).
The coefficient \(210\) makes the
counting estimate in Section~\ref{sec:end} convenient.

\begin{enumerate}
\item Construct \(2m-1\) equal requests of height \(B\) in successive
rounds. At the peak they can alternate in address order between
red and blue, starting and ending with red. Keep the \(m-1\) blue
requests until the end. Remove the \(m\) red ones together.
\item In the gaps between and outside the surviving requests,
test the triples. A perfect matching will tell us how to place
four requests at a time in each gap. The tests force a packing
close to the peak to reveal a large matching.
\end{enumerate}
The reduction constructs only lifetimes and heights. It knows
the list of triples and never computes a matching.
We use integer time starting with slot \([0,1)\), followed by one
unit slot for each event. Requests ending at \(\tau\) depart before
those starting at \(\tau\) arrive. A request created at \(\tau\) and
removed at \(\tau'\) has lifetime \([\tau,\tau')\). Every replacement uses
a new request. Continuing requests keep their addresses.

\section{Forcing separate address intervals}\label{sec:prefix}

It is easy to draw a packing with \(m\) gaps of height \(B\).
The issue is whether an algorithm can avoid the gaps by putting
all surviving requests next to each other. We control this
possibility by using different departure times. In this section,
red and blue identify these times. They impose no placement
constraints. Recall \(K=3^\ell B\) and \(B=7b\).

The following choice limits the largest request. Let \(z\) be
the smallest positive integer with \(3^z\ge L\). Put
\[
           r=3^z,\qquad h=(r-1)/2,\qquad w=K/r .
\]
Then \(L\le r\le 3L\) and \(z\le\ell\), since \(L\le m\le3^\ell\).
In particular \(w=B3^{\ell-z}\) is a multiple of seven.

\begin{lemma}[Separating the rooms]\label{lem:space}
There is a list of \(7m+r-7\) requests of load \(K\) in every one
of \(1+5h+8(\ell-z)\) slots. Its maximum height is \(3w\).
Its last slot consists of \(m\) red and \(m-1\) blue requests of
height \(B\). The following properties hold.
\begin{enumerate}
\item In a packing of height \(K\) the colors can alternate in
address order, starting and ending with red.
\item Fix an integral packing of height \(K+D\), where
\(0\le D<w/7\). Remove the final red requests and keep the
blue requests in place. Among the \(m\) gaps left by the blue
requests, including the two outside gaps, at most
\[
                 \left(1+\frac{120(\ell-z)}{b}\right)D
\]
have length different from \(B\). A gap may have length zero.
\end{enumerate}
\end{lemma}

We explain a division into three first. We then use this division
to produce the first \(r\) alternating requests and finally to
replace them in \(\ell-z\) rounds.

\subsection{Dividing a request into three}\label{sec:table}

At the beginning of
round \(i\), for \(z\le i<\ell\), the \(3^i\) requests, called
parents, have height \(21a_i\), where \(a_i=b\,3^{\ell-i-1}\).
Indeed \(3^i\cdot21a_i=K\). Process first the red parents and
then the blue parents. During a phase for color \(c\), let \(n_c\)
be the number of parents of that color at the start of the round.
At each of the following four events multiply all multiplicities
in the table by \(n_c\). The unit of height is \(a_i\) and \(\bar c\)
denotes the other color.

\begin{center}
\begin{tabular}{cll}
\toprule
Event & Departures & Arrivals\\
\midrule
1 & parent \(21\) & \(10,\ 11\)\\
2 & \(10\) & \(7\) of color \(c\), \ \(3\)\\
3 & \(11\) & \(7\) of color \(c\), \ \(4\)\\
4 & \(3,\ 4\) & \(7\) of color \(\bar c\)\\
\bottomrule
\end{tabular}
\end{center}
We retain the four slots even if \(n_c=0\). All children of height
\(7a_i\) remain until the end of the round. In particular a blue
child of a red parent stays throughout the blue phase. The new
children become parents only in the next round. Each row has
equal arriving and departing heights. If the old color counts
are \(x,y\), the new ones are \(2x+y,x+2y\). Their difference
stays one and their sum triples. If there is at least one such round,
its last children have height \(7b=B\).

For a placement without unused space, replace each parent in
its own interval as in Figure~\ref{fig:replace}. The child
colors in increasing address order are \(c,\bar c,c\).
Such an ordered triple starts and ends with the original color.
Replacing consecutive parents of different colors thus preserves
alternation. It remains to construct the initial alternating list.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.482cm,y=.665cm]
\newcommand{\piece}[5]{\draw[draw=#4,fill=#4!8,line width=.55pt]
 (#1,#2) rectangle ++(#3,.79);
 \node[text=#4] at (#1+#3/2,#2+.395){\small #5};}
\piece{0}{4.4}{21}{rust}{parent \(21\)}
\piece{0}{3.3}{10}{navy}{\(10\)}
\piece{10}{3.3}{11}{navy}{\(11\)}
\piece{0}{2.2}{7}{rust}{\(7\)}
\piece{7}{2.2}{3}{navy}{\(3\)}
\piece{10}{2.2}{11}{navy}{\(11\)}
\piece{0}{1.1}{7}{rust}{\(7\)}
\piece{7}{1.1}{3}{navy}{\(3\)}
\piece{10}{1.1}{4}{navy}{\(4\)}
\piece{14}{1.1}{7}{rust}{\(7\)}
\piece{0}{0}{7}{rust}{\(7\) red}
\piece{7}{0}{7}{teal}{\(7\) blue}
\piece{14}{0}{7}{rust}{\(7\) red}
\foreach \y/\lab in {4.4/start,3.3/event 1,2.2/event 2,1.1/event 3,0/event 4}{
\node[navy,anchor=east] at (-.19,\y+.395){\small \lab};}
\end{tikzpicture}
\caption{Replacing a red parent. Addresses increase from left to right.
At the fourth event the departing requests of heights \(3\) and \(4\)
together make space for the blue child. Heights are in units of \(a_i\).}
\label{fig:replace}
\end{figure}

\subsection{What is forced inside one interval}\label{sec:local}

Consider a parent bounded on either side by a request fixed
throughout its phase or by a strip boundary. The interval
between these boundaries contains just this parent at the start.
Suppose it has less than \(a_i\) unused at each of the five
snapshots consisting of the start and the four event slots.
We show that its three children have the same color order as
in Figure~\ref{fig:replace}, whatever the placement.

Divide heights by \(a_i\). The interval now has length \(21+\sigma\),
where \(0\le \sigma<1\). Any arriving request meeting the interior
must stay within these boundaries. To cross a boundary it would
have to overlap a continuing request or leave the strip. This
uses only the two fixed boundaries, regardless of the amount of
space elsewhere. Since all heights inside are integers,
less than one unit of unused space forces exactly \(21\) occupied
units at each snapshot. At the first event the only nonnegative
combination of \(10\) and \(11\) with sum \(21\) uses one of each.
Indeed two \(10\)'s fall short by one and two \(11\)'s are
too large. At the second event the \(11\) stays, so the new requests must
sum to \(10\). Since \(3\) does not divide \(10\) and two \(7\)'s
are too large, the only choice is \(7+3\). At the third event
the \(7\) and \(3\) stay. The new requests must sum to \(11\).
Here \(4\) does not divide \(11\) and two \(7\)'s are again too
large. This forces \(7+4\).

Suppose the \(10\) was to the left of the \(11\). The other order
follows by reflection. When the \(10\) departs, neither new request
fits to the right of the \(11\), since less than one unit was
unused there. Thus the \(7,3\) pair is entirely to its left.
When the \(11\) departs, any gap to the left of or within this
pair has length less than one. Hence the \(7,4\) pair must be to
the right of the \(7,3\) pair. At the last event the single arriving
\(7\) must use some of both vacated intervals, since
\(3+\sigma<7\) and \(4+\sigma<7\). A persistent \(7\) between them would
prevent this. Consequently the two persistent children are
the outside children and the new child is the middle one.
The unused space among and around them is still \(\sigma<1\).

\subsection{Producing the first alternating list}\label{sec:head}

Starting with a single request of height \(K\) would violate
our bound on the largest height. We start with one request of height \(w\), called the
\emph{head}, and \(h\) waiting requests of height \(2w\). Their total
is \((1+2h)w=K\). One waiting request is due in each of \(h\)
iterations. In an iteration perform the following five events.
\begin{enumerate}
\item Remove the current head and the waiting request due now.
Issue one request of height \(3w\).
\item In four events divide this request as in the table for a
red parent with unit \(a=w/7\). The first child, introduced at
event 2 of the table, stays red. The child introduced at
event 3 becomes the next head. The last child stays blue.
\end{enumerate}
The last head is red. All children other than the current head
remain fixed until this part ends. In a packing at the peak put
the first head at the left, followed by the waiting requests in
their order of departure. At each iteration use the merged space
for red, blue and the new head in that order. The same procedure works for any odd target length.
For an illustration with seven children, writing
\(\mathsf H\) for the head, \(\mathsf W\) for a waiting request
and \(\mathsf r,\mathsf b\) for the two colors, the orders are
\[
 \mathsf{HWWW},\qquad \mathsf{rbHWW},\qquad
 \mathsf{rbrbHW},\qquad \mathsf{rbrbrbH}.
\]

\paragraph{Why a small excess cannot change the order.}
First consider the lifetimes, which are specified by the
reduction. Number the waiting requests in order of departure.
In iteration \(\iota\) exactly the current head and waiting request
\(\iota\) leave at the merge. Every other waiting request remains at
its address. In particular every waiting request eventually
takes part in one of these prescribed pairs of departures.

Now consider an arbitrary packing with \(D<w/7\). The departing
pair must be adjacent in address order. If a continuing request
separated them, each free interval would have length at most
\(2w+D<3w\). Even for an adjacent pair the new \(3w\) request has
to use the gap they leave. All other gaps together have length
at most \(D\). They cannot accommodate any of the arrivals of
the next four events, whose minimum height is \(3w/7\).
Section~\ref{sec:local} applies with unit \(w/7\). It forces the
order red, blue, head or its reflection.

After the first division orient the address axis from the red
child toward the head. The permanent blue child blocks the head
on its rear side. The next waiting request must therefore be
ahead of the head. If the next division reverses the order,
the new head is trapped between the previous and the new blue
child. This would prevent the very next prescribed merge. Hence
through the penultimate division the head always moves forward.
No waiting request can have been behind the first two children.
It would stay there until its scheduled departure and by then
a permanent child would separate it from the head, contradicting
adjacency. In the last division both outside children count as red,
so either orientation gives alternation. This also covers \(h=1\).

There are \(1+h\) initial requests and eight arrivals per iteration,
one merged request and seven in the table. The subsequent ordinary
rounds add seven requests per parent. The total is
\[
  1+9h+7\sum_{i=z}^{\ell-1}3^i
     =1+9h+7(3^\ell-r)/2=7m+r-7.
\]
There are five events per iteration and eight per ordinary round.
The maximum height is \(3w\). The construction at height \(K\) now
proves the first assertion of Lemma~\ref{lem:space}.

\subsection{How many parents can fail the test?}\label{sec:lists}

The local argument used two fixed boundaries. It cannot simply be
applied to every parent. For example, two adjacent red parents
depart together, so either can use the space vacated by the other.
We keep track of stretches of the address order where colors still
alternate. Inside each stretch, blue parents separate the red ones
during the red phase. Once these red parents have been replaced
successfully, their children supply the fixed boundaries for the
blue phase.

\Needspace{12\baselineskip}
\paragraph{Invariant at the start of round \(i\).}
Sort the \(3^i\) parents by address. Mark disjoint lists of
consecutive entries in this order. The colors within each
list alternate. A list end may be marked \emph{protected}
if it coincides with the corresponding end of the entire order
and the entry there is red. Every end without this mark is
\emph{exposed}. The lists record what we can prove about an
arbitrary packing. No list is part of the DSA input.

Let \(u_i\) count parents in no list and \(e_i\) count exposed ends,
counting the two ends of a singleton separately. At level \(z\)
we have one list of length \(r\) with both ends protected.
Consequently \(u_z=e_z=0\). We will keep a red parent only if its
division is forced. We keep a blue one only if the children of
its two red neighbors give us fixed boundaries and its own
division is forced.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1.27cm,y=.7cm,font=\small]
\foreach \x in {1,...,9}{
 \ifodd\x\def\shade{rust}\else\def\shade{teal}\fi
 \draw[fill=\shade!10,draw=\shade] (\x-.47,2) rectangle (\x+.47,3);
 \node[\shade] at (\x,2.5) {\x};
}
\foreach \x in {1,2,3,7,8,9}{
 \ifodd\x\def\first{rust}\def\mid{teal}\else\def\first{teal}\def\mid{rust}\fi
 \draw[draw=\first,fill=\first!22] (\x-.47,0) rectangle (\x-.157,.86);
 \draw[draw=\mid,fill=\mid!22] (\x-.157,0) rectangle (\x+.157,.86);
 \draw[draw=\first,fill=\first!22] (\x+.157,0) rectangle (\x+.47,.86);
}
\draw[navy,thick] (.42,3.15)--(.42,1.9) (.42,.98)--(.42,-.08)
 (9.58,3.15)--(9.58,1.9) (9.58,.98)--(9.58,-.08);
\draw[navy,dashed,very thick] (3.54,.99)--(3.54,-.1) (6.46,.99)--(6.46,-.1);
\draw[rust,thick] (4.6,2.08)--(5.4,2.92) (4.6,2.92)--(5.4,2.08);
\draw[navy] (3.55,1.85)--(3.55,1.63)--(6.45,1.63)--(6.45,1.85);
\node[navy] at (5,1.24){omit \(4,5,6\)};
\node[navy] at (5,.41){\(9\) unlisted};
\node[navy] at (2,-.48){\(9\) in the first list};
\node[navy] at (8,-.48){\(9\) in the second list};
\end{tikzpicture}
\caption{One failed red test at position \(5\) in a list of nine
parents with both ends protected. Suppose all other eligible
tests succeed. The blue neighbors \(4\) and \(6\) lose a fixed
boundary. The six retained parents give \(18\) of the \(27\)
children. The two dashed ends are exposed. The drawings show
the proof lists. We make no claim about the order or parentage
of the other nine children.}
\label{fig:trim}
\end{figure}

\begin{proof}[Proof of the second part of Lemma~\ref{lem:space}]
We construct the lists for level \(i+1\) from those for level \(i\).
The test for a given color has five snapshots, one just before
the phase and one after each of its four events. We count unused
space separately at each snapshot because its location can
change during the phase.

\emph{Step 1. Test the red parents.}
Test each red entry in a list for which both neighbors are
available in that list, allowing the strip boundary on a protected
side. The neighbors, if present, are blue parents. They stay
fixed during the red phase. The test fails if the intervening
interval has at least \(a_i\) unused at any of the five snapshots.

The tested intervals have disjoint interiors. At a fixed snapshot
the total unused space is \(D\), since the load is \(K\). At most
\(D/a_i\) intervals can fail at this snapshot. Summing over the five
snapshots bounds the total number \(F_{\rm r}\) of failed red tests by
\(5D/a_i\). Each successful test gives a consecutive alternating
triple by Section~\ref{sec:local}. Less than \(a_i\) is unused in
total inside the test interval. During the blue phase no arrival
can fit between the three persistent children.

\emph{Step 2. Obtain fixed neighbors for the blue parents.}
Trim two entries from each exposed side of each original list,
stopping if the list empties. Also delete from consideration each
failed red entry and its two neighbors in the original list when
present. These deletions change only the proof lists.

Every remaining red entry has passed its test. Every remaining
blue entry had two successfully tested red neighbors in the
original list. To see the second assertion, a protected end is
red. At an exposed end the two trimmed positions ensure that
the red neighbor of a retained blue entry was eligible for a
test, even if that neighbor was itself trimmed. A failed test
would have deleted this blue entry.

Each of the two successful red intervals extended up to this
blue parent. At the end of the red phase each contains only
its three children. The closest child on either side of the
blue parent therefore bounds an interval containing just that
parent. These two children stay fixed during the blue phase.

\emph{Example of trimming.}
Consider an alternating list starting with red at an exposed
left side. Its first red entry may lack a fixed left neighbor.
Its second entry, which is blue, would then lack a certified
red child on the left during the blue phase. Removing both
entries avoids this problem. If the list instead starts with
blue, its second entry is red. Provided a third entry exists,
the second entry can already be tested between the first and
third entries. Its children can protect the third entry even
though the first two entries are trimmed from the proof list.

\emph{Step 3. Test the remaining blue parents.}
Use these intervals for the same five-snapshot test during
the blue phase. Their interiors are disjoint. The number \(F_{\rm b}\)
of failed blue tests is at most \(5D/a_i\). Delete each of these
failed blue entries from consideration.

\emph{Step 4. Verify the invariant.}
Consider the maximal consecutive runs of surviving entries in
each original list. Replace every entry of a run by its three
children. Each such triple alternates. For neighboring red and
blue parents, the blue parent bounded the red test and the
nearest child of the red parent then bounded the blue test.
There can be no intervening child. The adjoining colors differ,
since the outer children have their parent's color. Each new
list thus consists of consecutive, alternating entries. A surviving
protected end is still protected. Its outer child is red and no
arrival can fit in the outside space of length less than \(a_i\).

\emph{Step 5. Bound the loss.}
Trimming costs at most \(2e_i\) entries. Each red failure costs
at most three entries and each blue failure at most one.
The total number of entries triples, and every surviving entry
gives three distinct children in the new lists. Trimming a list
at an exposed end does not increase its number of exposed sides.
Removing an interval of entries for a failure creates at most
two new exposed sides. This remains true if some positions had
already been removed.
Thus we have bounded both the unlisted children and the new
exposed ends. We now combine these two estimates.

\emph{Step 6. Choose a weight for exposed ends.}
An old exposed end may cost two trimmed parents, hence six
unlisted children. One exposed end can remain. With weight
\(\alpha\) per end this costs \(6+\alpha\). We want the contribution
from old losses to grow by at most the factor three by which the
number of parents grows. This requires \(6+\alpha\le3\alpha\),
so the smallest sufficient weight for this estimate is three.
Define \(\Phi_i=u_i+3e_i\). In Figure~\ref{fig:trim} the new value is
\(9+3\cdot2=15\). In general,
\[
\begin{aligned}
 u_{i+1}&\le3(u_i+2e_i+3F_{\rm r}+F_{\rm b}),\\
 e_{i+1}&\le e_i+2F_{\rm r}+2F_{\rm b},\\
 \Phi_{i+1}&\le3u_i+9e_i+15F_{\rm r}+9F_{\rm b}\\
        &\le3\Phi_i+(15+9)\,5D/a_i.
\end{aligned}
\]
For the third line, expand \(u_{i+1}+3e_{i+1}\). A failed red
test contributes \(3\cdot3+3\cdot2=15\) and a failed blue test
contributes \(3\cdot1+3\cdot2=9\). The contribution from the
old lists is \(3u_i+(6+3)e_i=3\Phi_i\).
We have therefore proved the recurrence
\begin{equation}\label{eq:rec}
       \Phi_{i+1}\le3\Phi_i+120D/a_i,\qquad \Phi_z=0.
\end{equation} The contribution from round \(i\) is
multiplied by three in each of the \(\ell-i-1\) remaining rounds.
Since \(a_i=b\,3^{\ell-i-1}\), substitution gives
\[
 \Phi_\ell\le\sum_{i=z}^{\ell-1}
       3^{\ell-i-1}\frac{120D}{b\,3^{\ell-i-1}}
       =\frac{120(\ell-z)D}{b}.
\]

\emph{Step 7. Count gaps of length exactly \(B\).}
At most \(u_\ell+e_\ell\le \Phi_\ell\) red entries lie outside
the lists or at an exposed end. Each other red entry has blue
neighbors on both sides, allowing a strip boundary at a protected
end. It is the only red entry in its gap. The corresponding gaps
are distinct. After the red requests leave, each such gap has
length \(B+\sigma\), where \(\sigma\) was the unused space there. The sum of
these nonnegative integers \(\sigma\) is at most \(D\). Thus at most
\(D\) of the gaps counted this way are too long. At least
\(m-120(\ell-z)D/b-D\) have length exactly \(B\).
\end{proof}

\Needspace{11\baselineskip}
\section{How four requests can compare two ranks}\label{sec:rooms}

We now describe the list issued when the red requests depart.
First ignore the blue requests. Imagine \(m\) separate intervals
of length \(B\), called rooms. For a packing at the peak we must
give each request a fixed address in its room. To recover a
matching, we will only use the fact that requests stay in their
rooms and that the total height in a room never exceeds \(B\).

For this section and the next, the construction works with
\emph{any} integer \(U\ge6\) and \(B=4U\). The choice
\(U=210L\) will be important only when we count rooms in
Section~\ref{sec:end}. A \emph{checkpoint} is a specified slot.
We will announce each such slot as we construct the list.
A room is called \emph{regular} if it has load \(B\) at the first
four checkpoints and contains exactly four requests at every
subsequent checkpoint. At the later checkpoints it may have unused
space. Between checkpoints it may even have fewer than four requests.

\paragraph{An example to keep in mind.}
Take \(q=2\) and \(m=3\) with the triples
\[
  (0,1,0),\qquad (1,0,1),\qquad (0,0,1)
\]
in this order. The first two form a perfect matching. Think
of three rooms, one for each triple. In the first room the
triple's index is always \(0\). The coordinate to be reported
changes from \(0\) to \(1\) and back to \(0\), but the decision to
select this triple must persist. This example illustrates only
the suffix, so we need no padding.

\begin{lemma}[Tests in separate rooms]\label{lem:verify}
Let \(T\) be a list of \(m\ge2\) triples with \(q\) elements in each
coordinate set, every element occurring at least once. Put
\(L=\lceil\log m\rceil\). There is a list of \((56L+18)m\) requests
on \(56mL+16\) slots with \(56L+12\) checkpoints. All heights are
integers in \([U-1,U+1]\). Exactly \(4m\) requests are active in every
slot, and the peak is \(mB\).
\begin{enumerate}
\item If \(T\) has a perfect matching, the list fits in \(m\) rooms
of height \(B\) with fixed contiguous address intervals.
\item Assign each request for its entire lifetime to a room or
to the outside. Assume that the load in each room is at most
\(B\) in every slot. If \(G\) rooms are regular, then \(G\le m\)
and the assignment gives a matching of size at least \(q-(m-G)\).
\end{enumerate}
\end{lemma}

The second assertion uses weaker conditions than a strip
packing. It allows any number of rooms and imposes no condition on
the outside. A request keeps its room, but we need no addresses
within the room. This distinction will allow us to apply the
same proof to Round-UFP in Corollary~\ref{cor:copies}. In DSA
the gaps of the wrong length form the outside.

\subsection{Roles and ranks}

We use four roles. The two \(T\) roles will identify a triple in
the list \(T\). The two \(C\) roles will identify a position in a
list for the coordinate currently under consideration. The signs
specify the order used in replacing the requests. They are
encoded entirely in the lifetimes.

\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Role & \(T^-\) & \(T^+\) & \(C^+\) & \(C^-\)\\
\midrule
Normal height & \(U\) & \(U\) & \(U\) & \(U\)\\
Replacement order & decreasing & increasing & increasing & decreasing\\
\bottomrule
\end{tabular}
\end{center}

We call the four columns of this table roles 1, 2, 3 and 4,
respectively. Each role always has \(m\) requests, one for each
rank \(0,\ldots,m-1\). The table gives their intended address
order from left to right. A packing is free to use any order.

\subsection{Initializing the four roles}\label{sec:init}

All four normal heights are equal. We first need to ensure that
a regular room actually contains one request of each role.
The following four checkpoints do this using just the three
heights \(U-1,U,U+1\). The entries are the differences from \(U\).
The first row creates all four batches. In each following row
use a single event to replace both indicated batches in full.
All other requests stay. Each row has load \(mB\) in total.

\begin{center}
\begin{tabular}{@{}clrrrr@{}}
\toprule
Checkpoint & Roles replaced & 1 & 2 & 3 & 4\\
\midrule
1 & all created & \(+1\) & \(-1\) & \(0\) & \(0\)\\
2 & 3 and 4 & \(+1\) & \(-1\) & \(+1\) & \(-1\)\\
3 & 2 and 3 & \(+1\) & \(0\) & \(0\) & \(-1\)\\
4 & 2 and 3 & \(+1\) & \(-1\) & \(+1\) & \(-1\)\\
\bottomrule
\end{tabular}
\end{center}

Now replace the four roles in order \(1,2,3,4\), using one event
per role and returning each to height \(U\). The slots after
these events are checkpoints 5 through 8. During this return
each decrease precedes the corresponding increase, so the load
never exceeds \(mB\). From now on every change replaces a single
role. Such a change can take many events. The slot after each
complete change is a checkpoint.

\begin{lemma}[One request of each role]\label{lem:roles}
In a regular room there is exactly one request of each role
at checkpoint 4 and at every later checkpoint.
\end{lemma}
\begin{proof}
A room holds at most four requests, since \(5(U-1)>4U\). A full
room holds four, since \(3(U+1)<4U\). At each of the first four
checkpoints in a regular room the four differences must therefore
sum to zero.

At checkpoint 1 the counts of roles 1 and 2 must agree. Call
their common count \(k\). Thus \(k\) is \(0\), \(1\) or \(2\).
These particular requests stay until checkpoint 2. There
the other \(4-2k\) requests must be evenly divided between
roles 3 and 4. Thus the four counts at checkpoint 2 are
\[
                            k,\ k,\ 2-k,\ 2-k.
\]
For example, \(k=0\) would put two requests of each of roles
3 and 4 in the room. We still have to rule this out.
At checkpoint 3 the requests of roles 1 and 4 stay, with
differences \(+1\) and \(-1\). The other two roles now contribute
zero, so \(k=2-k\). Hence \(k=1\). At checkpoint 4 there is still
one request of each of roles 1 and 4. Two positions remain.
The two new requests must have opposite differences, so one
has role 2 and the other role 3. This step is needed because
the two zero differences at checkpoint 3 did not distinguish
those roles.

Thereafter only one role changes between two checkpoints.
The three continuing requests stay in the room. All old requests
of the changing role have departed at the next checkpoint,
so the fourth request there belongs to the new batch of that
role. Induction proves the claim.
\end{proof}

\paragraph{Placing the initial batches.}
In the intended packing use one request of each role in the
order of the table. At checkpoints 2, 3 and 4 the two replaced
roles are adjacent and have the same combined height before
and after the event. Place the new pair inside the old pair's
interval. At checkpoints 5 and 7 shorten the first role of
a pair at its boundary with the second. At checkpoints 6 and
8 let the second use the released unit. This yields four
consecutive intervals of height \(U\). Batches at these first
eight checkpoints are issued all at once per role, so any
bijection of their ranks to rooms is possible.

\subsection{Why the direction of change matters}

An ordinary change takes \(m\) events. In an increasing change
replace rank \(0\), then rank \(1\), and so on through rank \(m-1\).
At the event for \(x\), end the old request of rank \(x\) and start
the new request of rank \(x\). In a decreasing change use the
opposite order. The rank of a request is fixed from its creation
until it departs. If increasing changes of its role start at
times \(\tau_1\) and \(\tau_2\) with no intervening change of that role, the
request of rank \(x\) created in the first change has lifetime
\([\tau_1+x,\tau_2+x)\). This describes how the order is encoded by
endpoints alone.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1.38cm,y=.62cm]
\foreach \x in {1,...,5}{
 \draw[gray!45,dashed] (\x,-.3)--(\x,5.25);
 \node[navy,above] at (\x,5.25){\small \the\numexpr\x-1\relax};
}
\node[anchor=east,navy] at (.7,5.58){\small rank};
\foreach \x in {1,...,5}{
 \pgfmathsetmacro{\yy}{5-\x}
 \draw[draw=navy,fill=navy!9] (0,\yy) rectangle (\x,\yy+.70);
 \draw[draw=teal,fill=teal!11] (\x,\yy) rectangle (6,\yy+.70);
}
\draw[navy,ultra thick] (0,3.35)--(2,3.35);
\draw[teal,ultra thick] (4,1.35)--(6,1.35);
\node[navy,anchor=east] at (-.12,3.35){\small old rank \(1\)};
\node[teal,anchor=west] at (6.12,1.35){\small new rank \(3\)};
\node[navy,below] at (0,-.12){\small checkpoint};
\node[teal,below] at (6,-.12){\small checkpoint};
\foreach \row in {0,1,2}{
 \draw[rust,fill=rust!10] (0,-1.65-\row*.63) rectangle (6,-1.18-\row*.63);}
\node[rust,anchor=west,align=left] at (6.12,-2.05)
 {\small three continuing\\[-2pt]\small requests};
\end{tikzpicture}
\caption{An increasing change. Time runs to the right. The highlighted
old and new lifetimes can share a room with the three continuing
requests below. The pale bars above the checkpoint labels show
the other ranks in the batch. If the old rank were \(3\) and
the new rank \(1\), both would be present between events \(1\) and \(3\).}
\label{fig:order}
\end{figure}

\FloatBarrier
A room cannot hold five requests because \(5(U-1)>4U=B\).
By Lemma~\ref{lem:roles}, three continuing requests occupy the
room during a change. The old and new requests of the changing
role therefore cannot overlap in time. The old one must depart
no later than the arrival of the new one. It follows that
\begin{equation}\label{eq:mon}
 \begin{array}{ll}
 \text{increasing change}&\text{old rank}\le\text{new rank},\\
 \text{decreasing change}&\text{old rank}\ge\text{new rank}.
 \end{array}
\end{equation}
For example, in the increasing order of Figure~\ref{fig:order}
a room changing from rank \(1\) to rank \(3\) waits through two
events. The reverse transition would put five requests into
the same room. In decreasing order rank \(x\) is processed at
offset \(m-1-x\), so the numerical inequality reverses.
The order restriction holds even if the room has unused space or is missing its
fourth request for many intermediate events.

\subsection{A comparison of two bits}\label{sec:compare}

Choose two roles \(A\) and \(E\) that are adjacent in the table.
For each rank \(x\) of \(A\) prescribe a bit \(\alpha(x)\). For each rank
\(y\) of \(E\) prescribe a bit \(\zeta(y)\). We require the two bit lists
to have the same number of ones. The comparison is intended to
test \(\alpha(x)\le \zeta(y)\) at a particular checkpoint. Start with all
roles at their normal heights. In the following four ordinary
changes, the indicated adjustments are relative to the normal
height of each new request.

\begin{center}
\begin{tabular}{@{}cllc@{}}
\toprule
Change & Role replaced & New adjustment & Purpose\\
\midrule
1 & \(E\) & \(-\zeta(y)\) at rank \(y\) & make space\\
2 & \(A\) & \(+\alpha(x)\) at rank \(x\) & compare\\
3 & \(A\) & \(0\) at every rank & undo growth\\
4 & \(E\) & \(0\) at every rank & restore normal heights\\
\bottomrule
\end{tabular}
\end{center}
A change is executed even if every adjustment is zero.
The checkpoint after change 2 is the \emph{comparison checkpoint}.

\paragraph{What can be deduced in a regular room?}
Let \(x,y\) be the two ranks \emph{at the comparison checkpoint}.
The four normal heights sum to \(B\). The actual load is therefore
\(B+\alpha(x)-\zeta(y)\). Feasibility implies \(\alpha(x)\le \zeta(y)\).
The argument does not require the room to be full. Nor have
we assumed that either rank stayed fixed during the four changes.

\paragraph{What happens to the whole load?}
If the two lists have \(\omega\) ones each, the total loads after
the four changes are
\[
             mB-\omega,\qquad mB,\qquad mB-\omega,\qquad mB .
\]
During any one change the total moves monotonically between
the two endpoint loads. This proves the claimed peak bound
at all slots of the comparison.

\paragraph{How can we realize the comparison?}
In the intended packing keep both ranks fixed. If the two bits
are equal to zero, use the normal positions. If they are equal
to one, let the new request of role \(E\) give up the unit at
the boundary shared with \(A\). In change 2 the new \(A\) uses
that unit. Changes 3 and 4 undo these steps. Within a change
the old and the new request of that role in the room have the
same rank and hence meet exactly at an endpoint in time. All
requests keep their addresses for their entire lifetimes.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.79cm,y=.62cm]
\foreach \row/\lab/\a/\e in {4/initial/5/5,3/after 1/5/6,2/after 2/6/6,1/after 3/5/6,0/after 4/5/5}{
\node[navy,anchor=east] at (-.15,\row*1.1+.4){\small \lab};
\draw[fill=navy!9,draw=navy] (0,\row*1.1) rectangle (\a,\row*1.1+.8);
\draw[fill=teal!10,draw=teal] (\e,\row*1.1) rectangle (11,\row*1.1+.8);
\node[navy] at (2.5,\row*1.1+.4){\(A\)};
\node[teal] at (8.5,\row*1.1+.4){\(E\)};}
\draw[dashed,rust] (5,-.1)--(5,5.4);
\draw[dashed,rust] (6,-.1)--(6,5.4);
\end{tikzpicture}
\caption{A comparison of two ones. The dashed lines enclose the
single unit that changes hands. The two other roles stay fixed.
The drawing exaggerates the transferred unit.}
\label{fig:exchange}
\end{figure}

\subsection{Forcing equality during a whole sequence}\label{sec:pair}

Consider the two roles of one pair. Write \(x\) for the current
rank of its increasing role and \(y\) for that of its decreasing
role. Use only ordinary changes for these two roles. Changes of other roles are allowed. Write \(x_j\) for
bit \(j\) of \(x\) in \(L\) bits, most significant first, and
similarly for \(y_j\).

\begin{enumerate}
\item In the first \(L\) comparisons, for \(j=1,\ldots,L\) in
this order, test \(y_j\le x_j\).
\item Perform the desired operations in the middle. They may
replace members of the pair using ordinary changes.
\item In the last \(L\) comparisons, for \(j=L,\ldots,1\) in this
order, test \(x_j\le y_j\).
\end{enumerate}
Each outer comparison uses the same bit of the same rank set
on the two sides. Thus the numbers of ones agree. The two
roles of the pair are adjacent in the intended order.

\begin{lemma}[Equality in the middle]\label{lem:pair}
In a regular room the two ranks have one common, constant
value at every checkpoint from the comparison checkpoint of the last test of step 1
through the comparison checkpoint of the first test of step 3.
\end{lemma}
\begin{proof}
Index checkpoints by time. Across all these checkpoints \(x\) is
nondecreasing and \(y\) is nonincreasing by \eqref{eq:mon}.

\emph{Step 1. From the left we obtain \(x\ge y\).}
Let \((x^{(j)},y^{(j)})\) be the pair at the comparison for bit
\(j\) in step 1. Define \(\pref_j(\theta)=\lfloor\theta/2^{L-j}\rfloor\), the
integer represented by the first \(j\) bits of a rank \(\theta\).
Appending a bit gives
\[
 \pref_0(\theta)=0,\qquad
 \pref_j(\theta)=2\pref_{j-1}(\theta)+\theta_j .
\]
For instance, \(\pref_2(101_2)=2\) and \(\pref_3(101_2)=5\).
We prove
\[
                \pref_j(x^{(j)})\ge \pref_j(y^{(j)}).
\]
For \(j=1\) the first comparison gives precisely this inequality.
Suppose it holds at \(j-1\). The function \(\pref_{j-1}\) preserves
weak order, so
\[
 \pref_{j-1}(x^{(j)})\ge \pref_{j-1}(x^{(j-1)})
 \ge \pref_{j-1}(y^{(j-1)})\ge \pref_{j-1}(y^{(j)}).
\]
If the two outer prefixes differ, the larger is ahead by at
least one. Appending a bit doubles this difference and can
subtract at most one. If the prefixes agree, the comparison
for bit \(j\) gives the desired order. This proves the induction.
For \(j=L\), \(\pref_L(\theta)=\theta\), so \(x\ge y\) at the left endpoint.

\emph{Step 2. From the right we obtain \(y\ge x\).}
Read the comparison checkpoints of step 3 backwards. The bit
positions now occur in order \(1,\ldots,L\). The rank \(y\) is
nondecreasing in this direction and \(x\) is nonincreasing.
The tests give \(x_j\le y_j\). Thus the induction just proved,
with \(x\) and \(y\) exchanged, gives \(y\ge x\) at the right endpoint.

\emph{Step 3. Use both inequalities.}
Denote the ranks at the two endpoints by subscripts
\(\mathrm{left}\) and \(\mathrm{right}\). At any checkpoint between them,
\[
 y_{\mathrm{left}}\le x_{\mathrm{left}}\le x\le x_{\mathrm{right}}
 \le y_{\mathrm{right}}\le y\le y_{\mathrm{left}} .
\]
The chain begins and ends with the same number. Every
inequality is therefore an equality. Since a request has a
fixed rank, the conclusion also applies whenever a request of
either role is present between these checkpoints. During a
change the role can be temporarily absent.
\end{proof}

\paragraph{Why the reverse order is important.}
For three-bit ranks, the increasing role might move from
\(011\) to \(100\). Its second bit decreases even though the number
increases. The proof compares whole prefixes, whose values
cannot decrease. Reversing the order of the final comparisons
allows us to use this same fact when reading from the right.

\section{How to recognize a matching}\label{sec:verification}

We have seen how to keep two ranks equal during a sequence of
comparisons. Apply this first to \(T^+,T^-\) for the entire
matching test. Inside this sequence use \(C^+,C^-\) three times,
once for each coordinate. There are two issues to resolve.
A coordinate value can occur in several triples, and the same
triples must be selected for all three coordinates.

\subsection{One distinguished position for each value}

For a fixed coordinate \(g\in\{1,2,3\}\), recall that \(a_g(x)\)
is the number of triples with value \(x\) in coordinate \(g\).
Make a list \(W_g\) of length \(m\), indexed by ranks \(0,\ldots,m-1\).
\begin{itemize}
\item In the first \(q\) positions list the values \(0,\ldots,q-1\)
once each. Call these positions distinguished.
\item In the remaining positions list \(a_g(x)-1\) further
copies of each \(x\), in increasing order of \(x\).
\end{itemize}
The list is well defined since each value occurs and
\(\sum_x a_g(x)=m\). Write \(W_g(s)\) for the value at position \(s\).
The multiset of these values is the multiset of \(v_g(i)\) over
all triples \(i\). In particular, at every bit position these two
lists have the same number of ones. Define the class of a rank by
\[
           \chi(s)=
             \begin{cases}
              0 &\text{if }0\le s<q,\\
              1 &\text{if }q\le s<m .
             \end{cases}
\]
Class zero will encode selection.

\paragraph{The three rooms of Section~\ref{sec:rooms}.}
For the triples \((0,1,0),(1,0,1),(0,0,1)\), we get
\[
  W_1=W_2=(0,1,0),\qquad W_3=(0,1,1).
\]
Each list
has distinguished positions 0 and 1. After them \(W_1\) and
\(W_2\) have one extra zero, and \(W_3\) has one extra one.
The intended ranks are
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Triple rank \(i\) & \(s_1\) & \(s_2\) & \(s_3\) & Class\\
\midrule
0 & 0 & 1 & 0 & 0\\
1 & 1 & 0 & 1 & 0\\
2 & 2 & 2 & 2 & 1\\
\bottomrule
\end{tabular}
\end{center}
The two selected rooms exchange their coordinate ranks twice
without changing class. In the last room \(s_3=2\), although the
third coordinate is \(1\). The rank is a position, and the value
stored at that position is \(W_3(2)=1\).

For a concrete comparison take \(U=6\), so \(B=24\). In room 0
the second coordinate is \(1\), written \(01\) in two bits. To
test the last bit against the last bit of \(W_2(1)=1\), first
replace the \(6\) of role \(C^+\) by \(5\), then replace the \(6\)
of role \(T^+\) by \(7\). The load returns to \(24\). If the bit
on the right had been zero, \(C^+\) would have kept its normal
height and the increase of \(T^+\) would have required \(25\) units.

\subsection{The complete sequence}

Start at checkpoint 8 after the initialization of Section~\ref{sec:init}.
A bit comparison always means the four changes of
Section~\ref{sec:compare}, including the return to normal heights.
Use the following instructions.

\begin{enumerate}
\item Perform the first \(L\) comparisons of Section~\ref{sec:pair}
for \(T^+,T^-\).
\item For \(g=1,2,3\), in order, do the following.
\begin{enumerate}
\item If \(g>1\), change \(C^+\) and then \(C^-\) by class, as
specified below.
\item Perform the first \(L\) comparisons for \(C^+,C^-\).
\item For each \(j=1,\ldots,L\), test the following two inequalities
in succession, using the adjacent roles \(T^+\) and \(C^+\).
Here \(i\) and \(s\) denote the ranks of those roles at the
respective comparison checkpoints.
\begin{equation}\label{eq:coord}
      (v_g(i))_j\le (W_g(s))_j,\qquad
      (W_g(s))_j\le (v_g(i))_j .
\end{equation}
\item Perform the last \(L\) comparisons for \(C^+,C^-\).
\end{enumerate}
\item Perform the last \(L\) comparisons for \(T^+,T^-\).
Then end all requests together after the last checkpoint.
\end{enumerate}

\paragraph{Changing a coordinate role by class.}
Use two events instead of \(m\). For \(C^+\) replace all ranks of
class zero at the first event and all ranks of class one at
the second. For \(C^-\) replace class one first and class zero
second. Both changes use normal heights. Keep both events even
when a class is empty. The checkpoint is the slot after the second
event of each change. These are the only exceptions to the
ordinary rank order. Within a class the packing may choose a new
rank freely. The class itself is subject to the order argument
of \eqref{eq:mon}.

\paragraph{Counting slots, requests and checkpoints.}
Each comparison has four changes. Each change issues \(m\)
requests, takes \(m\) slots and ends with one checkpoint. A
class change still issues \(m\) requests but takes only two
slots. We count the two directions of each value test separately.

\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Part & Comparisons & Slots & Requests & Checkpoints\\
\midrule
Initialization & \(0\) & \(8\) & \(14m\) & \(8\)\\
Triple rank & \(2L\) & \(8Lm\) & \(8Lm\) & \(8L\)\\
Three coordinate ranks & \(6L\) & \(24Lm\) & \(24Lm\) & \(24L\)\\
Values in both directions & \(6L\) & \(24Lm\) & \(24Lm\) & \(24L\)\\
Four changes by class & \(0\) & \(8\) & \(4m\) & \(4\)\\
\midrule
Total & \(14L\) & \(56Lm+16\) & \((56L+18)m\) & \(56L+12\)\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Why the sequence works}

\begin{proof}[Proof of Lemma~\ref{lem:verify}]
\emph{Step 1. Construct a packing from a perfect matching.}
Give one room to each triple \(i\) and use the initial placement
of Section~\ref{sec:init}. In that room keep rank \(i\)
for both \(T\) roles. For coordinate \(g\) choose a bijection from
the triples to positions in \(W_g\) as follows. For each value \(x\)
there is exactly one selected triple with that coordinate.
Assign it the distinguished position for \(x\). Assign the other
\(a_g(x)-1\) triples to the remaining copies of \(x\) in any order.
In the room of triple \(i\) use the assigned position for both
\(C\) roles throughout this coordinate test.

These choices use every rank of every role exactly once in each
batch. The two ranks of each pair agree when compared, and the
values in \eqref{eq:coord} agree bit by bit. Thus
Figure~\ref{fig:exchange} gives fixed contiguous addresses at
every ordinary change. A selected triple always uses a distinguished
position and an unselected triple never does. Its old and new
positions therefore have the same class. At a class change they
depart and arrive at the same event, so the new request can use
the same normal address interval. This proves completeness.

\emph{Step 2. Recover the triple in a regular room.}
Fix an arbitrary assignment respecting the load in each room.
Lemma~\ref{lem:pair} for the \(T\) roles gives one triple rank \(i\)
throughout all three coordinate tests. Indeed, both changes by
class at each transition affect only the \(C\) roles. Every change
of a \(T\) role obeys its ordinary order, so the two ends of the
triple test enclose just the sequence allowed in that lemma. In particular two regular
rooms cannot give the same \(i\). At the first comparison checkpoint
of \eqref{eq:coord} for \(g=1\), each contains a different request
of role \(T^+\), and this batch contains each rank once.
This also gives \(G\le m\).

\emph{Step 3. Recover its coordinates.}
Apply Lemma~\ref{lem:pair} separately in each coordinate test.
It gives a common rank \(s_g\) for the \(C\) roles at every comparison
in \eqref{eq:coord} for this \(g\). Only now do we combine the
two inequalities in that display. They compare the same \(i\)
and the same \(s_g\), so all bits agree. Therefore
\[
                         v_g(i)=W_g(s_g).
\]
The two comparisons at different times would not suffice
without the constancy of the ranks between them.

\emph{Step 4. Check that selection persists.}
An ordinary increasing change cannot lower the class because
\(\chi\) is nondecreasing. An increasing change by class also
cannot lower it, by the nonoverlap argument. Thus along the
entire sequence the class for \(C^+\) never decreases. For \(C^-\)
it never increases. Both roles have class \(\chi(s_g)\) in the
middle of test \(g\). Between consecutive such middles we obtain
\[
 \chi(s_g)\le\chi(s_{g+1})\quad\text{from }C^+,\qquad
 \chi(s_g)\ge\chi(s_{g+1})\quad\text{from }C^-.
\]
It follows that the class is the same at all three middles.

\emph{Step 5. Count the selected triples.}
Select the triples of the regular rooms of class zero.
Two such rooms cannot give the same value in coordinate \(g\).
That would require both to use the unique distinguished position
of that value at the same comparison checkpoint. Only one
\(C^+\) request has that rank in that batch. The selected triples
therefore form a matching.
At one fixed comparison checkpoint of \eqref{eq:coord}, the
\(G\) regular rooms contain \(G\) different \(C^+\) requests.
Of all \(m\) such requests, exactly \(q\) have class zero and only
\(m-G\) requests can lie elsewhere. Thus the matching has at least
\(q-(m-G)\) triples.

\emph{Step 6. Check the input and the counts.}
The table above counts the eight initialization checkpoints
in eight slots. They create
\(4m+3\cdot2m+4m=14m\) requests. Each of the \(14L\) comparisons
has four ordinary changes and there are four changes by class.
Every subsequent change creates \(m\) requests and one checkpoint.
Thus
\[
 \begin{aligned}
 \text{requests}&=14m+(56L+4)m=(56L+18)m,\\
 \text{slots}&=8+56Lm+4\cdot2=56Lm+16,\\
 \text{checkpoints}&=8+56L+4=56L+12.
 \end{aligned}
\]
After the first slot, at each replacement as many requests start as end. Thus exactly \(4m\)
are active throughout. Initialization, comparisons and class changes each have load
at most \(mB\), with equality in the initial slot. Every
request survives at least through the checkpoint of its creation.
The input is computed from the bit lists and the change times.
The chosen bijections in step 1 appear only in the proof.
\end{proof}

\section{Counting the losses and proving the gap}\label{sec:end}

Join the two lists. At the end of Lemma~\ref{lem:space},
continue all \(m-1\) blue requests unchanged to the end of the
instance. End the \(m\) red requests together and immediately start
the list of Lemma~\ref{lem:verify}. We call the two parts the
prefix and the suffix. The peak is \(K\) because the prefix has
constant load \(K\) and the suffix adds at most \(mB\) to the
continuing load \((m-1)B\). More precisely, if the last prefix
slot is \([\tau-1,\tau)\), the first test slot is \([\tau,\tau+1)\).
Only the blue requests cross time \(\tau\).

\subsection{How many rooms stay regular?}

We first allow an arbitrary arrangement of the continuing
blue requests. This separates the counting argument from
the construction of the prefix. More generally, suppose that
the fixed requests leave a total length of \(mB+D\) and that
we have identified \(m-R\) separate gaps of length \(B\). Here
\(0\le R\le m\). We use these gaps as rooms. All remaining
space is the outside. In the present application \(R\) is the
number of gaps of length different from \(B\).

\begin{lemma}[Counting irregular rooms]\label{lem:count}
For \(B=4U\) and \(U\ge6\) an integral packing of the tests gives
\begin{equation}\label{eq:recovery}
 q-\nu(T)\le m-G
 \le R+4D+64L\,\frac{4R+D}{U-1},
\end{equation}
where \(G\) is the number of regular rooms. For \(U=210L\),
this is at most \(3R+5D\), and at most \(9D\) if \(R\le2D\).
\end{lemma}

\begin{proof}
A request must stay in one gap for its entire lifetime,
since the separating requests never move.

\emph{Step 1. Count the initial losses in units of height.}
At each of the first four checkpoints all \(4m\) new requests
together have height \(mB\). The available space has length
\(mB+D\), so exactly \(D\) units are unused. A room with load
less than \(B\) wastes at least one unit, by integrality. Thus
at most \(4D\) rooms fail one or more of the initial load tests.

\emph{Step 2. At a later checkpoint count requests.}
Let \(J_{\rm miss}\) be the number of rooms with fewer than four requests
at this checkpoint. The rooms together contain at most
\(4(m-R)-J_{\rm miss}\) requests because none can hold five. Since there
are \(4m\) active requests, at least \(4R+J_{\rm miss}\) are outside.
The total outside length is
\[
           (mB+D)-(m-R)B=RB+D .
\]
Every request has height at least \(U-1\). Hence
\[
       (4R+J_{\rm miss})(U-1)\le RB+D=4RU+D,\qquad
       J_{\rm miss}\le\frac{4R+D}{U-1}.
\]
The term \(4RU\) cancels. The outside must already accommodate
the requests corresponding to the \(R\) missing rooms before it
can accommodate requests lost elsewhere. For example, at
\(L=3\), \(U=630\), \(R=2\) and \(D=1\) the outside holds at most
eight requests of height at least \(629\). It already needs eight.
Indeed \(J_{\rm miss}\le9/629<1\), so no room loses a request
at this checkpoint.

\emph{Step 3. Sum over the checkpoints.}
There are \(56L+8\le64L\) further checkpoints. Counting a room
each time it fails can only overestimate the number we lose.
Thus at most \(R+4D+64L(4R+D)/(U-1)\) of the \(m\) intended rooms
are missing or irregular. The first inequality of
\eqref{eq:recovery} follows from Lemma~\ref{lem:verify}.
For \(U=210L\) use \(U-1\ge209L\). The coefficients of \(R\)
and \(D\) are at most \(1+256/209<3\) and \(4+64/209<5\).
Substituting \(R\le2D\) in \(3R+5D\)
would give only \(11D\). For \(R\le2D\) use \eqref{eq:recovery} directly, obtaining
\[
                    m-G\le (6+64\cdot9/209)D\le9D .
\]
\end{proof}

The distinction between the first four and later checkpoints is
essential. A room may be short by one unit of height at a
later checkpoint and still perform a valid comparison. Losing
an entire request costs at least \(U-1\) units in the count of
Step 2. This compensates for the \(O(L)\) checkpoints.

\subsection{The complete reduction}

\paragraph{What the reduction computes.}
Given \(F\), construct the triples, pad the list and compute
\eqref{eq:dimensions}. Issue the prefix requests in the order
of Section~\ref{sec:prefix}. To specify the suffix, count the
occurrences of each coordinate value, form the three lists
\(W_g\) and execute Section~\ref{sec:verification} in the stated
order. At each replacement record the end time of the old
request and the start time and height of the new one. Close
the remaining lifetimes at the common last endpoint.
These records determine \(I\) without supplying a matching,
a room assignment or any addresses.

\begin{proof}[Proof of Theorem~\ref{th:main}]
Let \(\gamma\) be the constant of Lemma~\ref{lem:gap}, chosen
at most one. Set \(c=\gamma/15120\).

\emph{Step 1. The Yes case.}
Take the alternating placement of Lemma~\ref{lem:space}.
Removing the red requests leaves \(m\) rooms of height \(B\).
Use the perfect matching to place the suffix inside them by
Lemma~\ref{lem:verify}. This attains the peak \(K\).

\emph{Step 2. The No case.}
Take an optimal packing. We may floor its bottoms as explained
in the introduction. Write its height as \(K+D\) with \(D\) a
nonnegative integer. If \(D\ge w/7\), the definition \(w=K/r\)
and \(r\le3L\) give \(D/K\ge1/(21L)\). Otherwise we can apply
Lemma~\ref{lem:space}. Since \(m=(3^\ell+1)/2\ge 2^\ell\)
(start at \(\ell=1\) and use \(m_{\ell+1}=3m_\ell-1\ge2m_\ell\))
and \(b=120L\), we have
\[
              \ell\le L,\qquad
              R\le\left(1+\frac{120(\ell-z)}{b}\right)D\le2D .
\]
Lemmas~\ref{lem:gap} and~\ref{lem:count} now give
\(\gamma m\le q-\nu(T)\le9D\). Moreover
\(K=(2m-1)\cdot840L\le1680mL\). It follows that
\begin{equation}\label{eq:cost}
            \frac{D}{K}\ge
             \frac{\gamma m}{9\cdot1680mL}
             =\frac{\gamma}{15120L}\ge\frac{c}{\log K}.
\end{equation}
Here \(L\le\log K\) because \(K\ge2m\). The earlier bound
\(1/(21L)\) also suffices.

\emph{Step 3. Check the encoding.}
The numbers of requests and slots before any optional filling are
\[
 n_0=(56L+25)m+r-7,\qquad
 T_0=56Lm+17+5h+8(\ell-z).
\]
They follow by adding the two counts, since a continuing blue
request is a single request. Both numbers are \(\Theta(mL)\),
as is \(K\). In particular all time endpoints and heights are
\(O(n_0)\). Lemma~\ref{lem:gap} gives
\(m=O(S(\log S)^p)\), so \(K=O(S(\log S)^{p+1})\) and the binary
output length is polynomial in \(S\). We can issue all requests
by traversing the listed events.

The first \(h\) iterations use the same constant number of heights.
Each ordinary round adds a constant number and the suffix uses
only three possible heights. This gives \(O(\log K)\) distinct
heights. Every prefix height is at least \(3b\) and every suffix
height is at least \(U-1\), so all are \(\Omega(\log K)\), using
\(\log K=\Theta(L)\). The largest height is \(3w=3K/r\).
Since \(L\le r\le3L\), its ratio to \(K\) is \(\Theta(1/\log K)\).

\emph{Step 4. Optional constant load.}
In any slot of load \(k\) add \(K-k\) requests of height one
lasting just that slot. This depends only on the input. In the
integral Yes packing the unused unit cells accommodate them.
In the No case deleting them from any packing recovers a
packing of the original requests. The load is now exactly \(K\)
in every slot.

In fact the number of added requests in any slot is at most
\(m\). The prefix is full. Initialization loses at most one unit
per room in the total load calculation. Each comparison goes
between loads \(mB-\omega\) and \(mB\) with \(0\le\omega\le m\),
and a class change keeps full load. There are \(56Lm+16\) test
slots. Hence the final number of requests \(n\) satisfies
\[
  n_0\le n\le n_0+m(56Lm+16)=O(m^2L).
\]
There is at most one additional height, and the maximum height
is unchanged. All endpoints and heights are still \(O(n_0)\),
so the requests need \(O(m^2L\log(mL))\) bits in total. This
is polynomial in \(S\), as required in Section~\ref{sec:time}.
\end{proof}

\subsection{What if a packing with split requests is supplied?}

Splitting a request of integral height \(h\) replaces it by \(h\)
requests of height one with the same lifetime. Their address
intervals need not be adjacent. We can provide an optimal
packing of a relaxation of this kind even in a No instance.

\begin{corollary}\label{cor:split}
\timebounds{} hold even if the input includes a packing at the peak
after splitting just the requests of height at most \(U+1\).
In particular, they hold if the cutoff is \(211\lceil\log K\rceil\).
\end{corollary}
\begin{proof}
Use the alternating prefix. Since \(U+1=210L+1<3b\), none
of its requests needs splitting at the smaller cutoff. All new
requests of the suffix are split. Assign their units in order
of arrival to free cells in the \(m\) rooms, releasing departing
units first. At each event the total number needed is at most
\(mB\). Hence the assignment always succeeds and no continuing
unit moves. This also accommodates the optional unit requests.
If the cutoff is increased, retain the cells of each newly
split prefix request in its original consecutive positions.
Use \(U+1\le211\lceil\log K\rceil\) and the polynomial bound
on \(K\) to finish the construction in polynomial time.
\end{proof}

\clearpage
\section{Consequences and restrictions on the heights}\label{sec:round}
\subsection{Separate copies of a path}

Regard the slots as successive edges of a path, each of integer
capacity \(B\). Each request uses a subpath of consecutive edges.
In Round-SAP every request must be assigned to one copy of this
path, with a fixed contiguous address interval in \([0,B)\).
In Round-UFP one again chooses one copy per request, but only
the sum of demands on each edge of each copy must be at most \(B\).
For both problems the objective is to minimize the number of copies.

Kar, Khan and Wiese~\cite{kkw} rule out an asymptotic polynomial-time
approximation scheme for both problems on uniform capacities unless
\(\mathrm P=\NP\). Here we use a fixed numerical capacity. We study
the absolute guarantee, which bounds the number of copies by
\((1+\varepsilon)\) times the optimum with no additive term.

\begin{corollary}\label{cor:copies}
For both Round-SAP and Round-UFP with demands in \(\{5,6,7\}\)
and capacity \(24\) on every edge it is NP-hard to distinguish optimum \(m\) from optimum at least
\[
                   m\left(1+\frac{\gamma}{351\lceil\log m\rceil}\right).
\]
The running time exclusions in \timebounds{} hold for the
absolute guarantee, with a possibly different common \(\rho\).
\end{corollary}
\begin{proof}
Use only the suffix, setting \(U=6\) and \(B=24\).
The initial load \(24m\) requires at least \(m\) copies.
In the Yes case Lemma~\ref{lem:verify} gives \(m\) copies, even
with the contiguous address requirement.

For the converse let a solution use \(m+\Delta\) copies. Call each
copy a room. At each of the first four checkpoints \(24\Delta\)
units are unused, so at most \(96\Delta\) rooms fail one or more of
these tests. At any later checkpoint the total deficit from
four requests per room is \(4(m+\Delta)-4m=4\Delta\). No room contains
five, so at most \(4\Delta\) rooms have fewer than four. Therefore
\[
 G\ge m+\Delta-96\Delta-64L\cdot4\Delta,\qquad
 q-\nu(T)\le m-G\le(95+256L)\Delta\le351L\Delta .
\]
This argument uses only the load constraints in the copies.
In a No instance \(q-\nu(T)\ge\gamma m\), which proves the gap.
Finally \(m=O(S(\log S)^p)\) gives \(L\le2\lceil\log S\rceil\)
for sufficiently large \(S\). Choose \(\Cacc>702/\gamma\) in
\eqref{eq:acc} and compare the number of copies with \((1+1/d)m\).
The substitutions in \eqref{eq:transfer} give all the stated bounds.
\end{proof}

\subsection{Smaller requests and fewer distinct heights}

In the prefix of Section~\ref{sec:prefix} the largest request
has height of order \(K/\log K\). We can reduce this substantially.
We place the tests in the middle of the instance. Some requests
that stay during these tests are distinguished by a row at
their arrival and a column at their departure. Constraints
from both ends of the instance limit how many tests can lose
their separating requests.

\begin{theorem}[Smaller requests]\label{th:small}
The gap in Theorem~\ref{th:main} and the conclusions of
\timebounds{} hold, with possibly different
positive constants, even when the largest height is
\(O(K/\log^2 K)\). The remaining restrictions in
Theorem~\ref{th:main} are preserved.
\end{theorem}

For this construction \(x=h_{\max}/K=\Theta(1/\log^2 K)\).
Thus it is NP-hard to distinguish \(\OPT(I)=K\) from
\(\OPT(I)\ge K+c'\sqrt{Kh_{\max}}\) for some constant \(c'>0\).
This is a hardness statement about deciding which of two
cases holds. Load bounds in the literature also address the
different question of how large the excess can be.

\begin{theorem}[Few distinct heights]\label{th:arity}
Assume SH. For every fixed integer \(t\ge0\) and every fixed
\(0<\eta<t+2\), there is no deterministic \((1+\varepsilon)\)-approximation
for DSA running in
\[
                         2^{O(d^{\,t+2-\eta})}\LL^{O(1)}
\]
on instances with at most \(11t+6\) distinct heights.
For \(t=0\) the heights may even be restricted to the fixed set
\(\{5,6,7,12,24,48\}\).
\end{theorem}

\paragraph{Reading the exponent.}
For six fixed heights the theorem excludes every exponent
\(O(d^{2-\eta})\) with \(0<\eta<2\) under SH. For \(t=1\) the
limit on the number of different heights is \(17\). Here the
heights may depend on the input. The theorem excludes
\(2^{O(d^{3-\eta})}\LL^{O(1)}\) time for every fixed
\(0<\eta<3\). In particular a quadratic exponent would be too
small on this family.

The reason for the exponent \(t+2\) is the number of available
rooms. An array starts with \(2r^2\) parents. Each of \(t\)
rounds creates \(r\) children per parent. About half the final
children become rooms, so \(m=\Theta(r^{t+2})\). The proof will
show that \(d\) proportional to \(r\) already separates Yes from
No. A power saving in \(d^{t+2}\) would then become a power
saving in the exponent for \sat{}.

More generally, under SH, for any fixed function
\(f\colon\mathbb N\to(0,\infty)\) with finite values, a bound of
\(f(k)2^{d^{g(k)}}\LL^{O(1)}\) for instances
with at most \(k\) distinct heights is impossible if \(g(k)=o(k)\).
Take a sufficiently large fixed \(t\) so that \(g(11t+6)<(t+2)/2\).
Absorb the fixed factor \(f(11t+6)\) and apply Theorem~\ref{th:arity}
with \(\eta=(t+2)/2\).

Appendix~\ref{app:grid} proves Theorem~\ref{th:small} and the
case of six fixed heights. Appendix~\ref{app:arity} proves
the general tradeoff by fixing the number of rounds and
letting each parent produce many children. For seven fixed
heights the gap increases to \(K\) versus \(K+\Omega(\sqrt K)\)
by Theorem~\ref{th:peak}. This also gives a sharper bound
under \(H_a\), stated in Corollary~\ref{cor:logpeak}.

\paragraph{Where to find the bounds.}
The table lists the guaranteed relative excess
\((\OPT(I)-K)/K\) in the No case. In every row a Yes
instance fits at the peak. The symbol \(p\) denotes the constant
in the size bound for the starting formula. In the row
for Appendix~\ref{app:arity}, \(t\ge1\) is fixed, \(r\) is the
number of children per parent and \(m=r^2(r^t+1)\).

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Construction & Lower bound on excess ratio & Upper bound on \(K\)\\
\midrule
Basic, Section~\ref{sec:end} & \(\Omega(1/\log K)\) & \(O(S(\log S)^{p+1})\)\\
Smaller requests, Appendix~\ref{app:grid} &
\(\Omega(1/\log K)\) & \(O(S(\log S)^{p+1})\)\\
Six fixed heights, Appendix~\ref{app:grid} &
\(\Omega(1/(\sqrt K\log K))\) & \(O(S(\log S)^p)\)\\
\(11t+6\) heights, Appendix~\ref{app:arity} &
\(\Omega_t(1/r)\) & \(O_t(S(\log S)^{p+1})\)\\
Seven fixed heights, Appendix~\ref{app:constant} &
\(\Omega(1/\sqrt K)\) & \(O(S(\log S)^p)\)\\
Smaller peak, Appendix~\ref{app:constant} &
\(\Omega(1/\log K)\) & \(O(S(\log S)^p)\)\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\section{Conclusion and open questions}

A useful way to check the basic reduction is to follow a hypothetical
approximate solution backwards. If a No instance admitted a
packing of height at most \((1+1/d)K\) for the accuracy of
\eqref{eq:acc}, then after flooring we would have
\(D\le K/d<w/7\). The last inequality follows from
\(1/d<c/\log K\le 1/(21L)\le w/(7K)\). The prefix would leave
at most \(2D\) gaps of the wrong length. The other gaps would
yield a matching missing at most
\[
 9D\le9K/d
       < \frac{9K\gamma}{15120\log K}
       \le\frac{9\cdot1680mL\gamma}{15120\log K}
       \le\gamma m
\]
triples. This contradicts the starting gap. The calculation
pinpoints the role of counting the four requests in a room.

\paragraph{Can one close the remaining logarithmic factor?}
For \(d=\lceil1/\varepsilon\rceil\) the upper bound in~\cite{jm}
has inner exponent \(O(d\log(2d))\). Under SH the inner exponent
cannot be \(o(d)\). Is \(2^{2^{O(d)}}\LL^{O(1)}\) time possible
for general DSA? A reduction in polynomial time to instances
with integral heights and peak at most \(2^{O(d)}\), with
polynomial-time recovery of a \((1+\varepsilon)\)-approximation
from an exact optimum, would suffice by Proposition~\ref{prop:exact}.

\paragraph{What would a larger gap require?}
A reduction of polynomial size with relative gap of order
\(\log\log S/\log S\) would permit \(d=O(\log S/\log\log S)\)
and exclude an inner exponent \(o(d\log d)\) under SH.
Appendix~\ref{app:ceiling} gives a limitation of the present
approach. Keeping the same prefix and changing only the tests
within its size bounds cannot increase the gap beyond order
\(1/\log K\). Thus a larger gap at comparable input sizes calls
for a different way of separating the address intervals.

\paragraph{How many checks does the matching test need?}
Lemma~\ref{lem:count} sums over \(56L+8\) checkpoints after
initialization. The estimate allows a room to fail at one of them
and pass all the others. Can one check several bits together
or show that a room lost to one test must also be lost to
many others? Either argument could reduce the loss from summing
over checkpoints. The limitation in Appendix~\ref{app:ceiling}
would still apply to the basic prefix.

\paragraph{What can be done with a fixed set of heights?}
The seven-height construction forces an excess of order
\(\sqrt K\) in the No case. Can one obtain the same computational
lower bound with fewer heights? In particular, Theorem~47
of~\cite{jm} exhibits a square-root excess with heights one,
two and three. Proving the complexity of distinguishing such
instances from instances packable at the peak is a separate
question. Our seven-height construction needs four heights for
its tests and three for the separating requests. Reducing the
number to three would have to address both parts.

\paragraph{Funding.}
Funded by the Deutsche Forschungsgemeinschaft (DFG, German Research
Foundation) -- Project number 453769249, Fine-grained complexity
and algorithms for scheduling and packing.

\paragraph{Use of AI.}
The research on dynamic storage allocation used ChatGPT Astra 6.2
and 6.3. ChatGPT proposed the reduction with oppositely ordered
ranks, developed the proofs and running time arguments, drafted
the manuscript and prepared the finite checks. The supplementary
material contains the programs and a guide to checking the
key proof steps by hand. The computations check only finite
instances. No independent manual verification by the authors
is claimed here.

\clearpage
\appendix

\section{How far can this prefix take us?}\label{app:ceiling}

Theorem~\ref{th:main} is a lower bound. We now construct a
packing that explains why an improvement in the order of the
gap requires changing more than the matching tests. This part
is independent of the lower bound proofs.

\begin{proposition}\label{prop:ceiling}
Keep the prefix of Section~\ref{sec:prefix} with its \(m-1\)
continuing blue requests. After the red requests leave, insert
any list of new requests of peak at most \(mB\) and individual
height at most \(B\). As \(\ell\) tends to infinity the resulting
instance admits a packing of height
\[
                        K+\left(\tfrac12+o(1)\right)K/\ell .
\]
In particular the relative excess on the No instances of
Theorem~\ref{th:main} has order \(1/\log K\).
\end{proposition}

\begin{proof}
The main idea is to use the same extra space in many rounds.
Once we have made groups of consecutive parents of the same
color we can keep doing so in every later round. We use the
extra space to create more such groups in every round.

\emph{Step 1. Reserve space.}
Write \(w_i=K/3^i\) for the height of a parent after \(i\) levels.
Choose
\[
        g_*=\ell^2,\qquad i_*=\lceil 5\log_3\ell\rceil,\qquad
        J=\ell-i_* .
\]
Here \(\log_3\) denotes a logarithm to base three. For all
sufficiently large \(\ell\) we have \(z\le i_*<\ell\). Use the
ordinary alternating placement through level \(i_*\). Above this
placement reserve a length \(D\), the least multiple of \(g_* w_{i_*}\)
at least \(K/(2J)\). Since \(g_* w_{i_*}\le K/\ell^3\) and
\(J=\ell-O(\log\ell)\), we have
\[
                   D=\left(\tfrac12+o(1)\right)K/\ell .
\]

\emph{Step 2. Maintain groups of one color.}
At the start of round \(i\), for \(i_*\le i<\ell\), keep one
alternating segment of length \(V\), some groups of \(g_*\) consecutive
parents of the same color, and empty intervals of total length
\(D\) partitioned into pieces of length \(g_* w_i\). Initially \(V=K\)
and there are no groups. These parts can occur in any order
in the strip.

A group of \(g_*\) parents of color \(c\) can be replaced inside its
own interval by three groups of \(g_*\) children, of colors
\(c,\bar c,c\). To see this, multiply each width in
Figure~\ref{fig:replace} by \(g_*\) and put \(g_*\) copies side by
side in the corresponding interval. Each enlarged block in the
figure represents separate requests with consecutive addresses.
They have the prescribed lifetimes because all requests in
the block are issued and removed at the same events. For example, the \(g_*\)
requests of height \(10a_i\) stand together, followed by the \(g_*\)
of height \(11a_i\). The \(g_*\) requests of height \(3a_i\) and the
\(g_*\) of height \(4a_i\) then form a single middle interval when
they leave. Thus the collective replacement respects every event.

\emph{Step 3. Shorten the alternating segment.}
Put
\[
               Z=\min\{D,\ \lfloor V/(2g_* w_i)\rfloor g_* w_i\}.
\]
Remove from consideration at one end of the segment a length
\(2Z\), partitioned into intervals of \(2g_*\) alternating parents
each. Allocate to each such interval one empty piece of length
\(g_* w_i\). For each interval proceed as follows.
\begin{enumerate}
\item In the red phase its \(g_*\) red parents depart. Use the
allocated empty piece for their entire replacement, exactly
as in Step 2. The \(g_*\) blue parents in the original interval
remain in their old positions.
\item In the blue phase the \(g_*\) blue parents depart. The
whole original interval is now empty. Replace the blue
parents in one half by the group rule. Leave the other half
empty.
\end{enumerate}
All groups that existed before this round use Step 2. Replace
the untouched alternating segment parent by parent in the
usual order. New children never participate in a second
replacement within this round. The new alternating length
is \(V-2Z\). There is again empty space of length \(D\), since
each borrowed piece has been replaced by one of the same
length. Each empty piece subdivides into three pieces of
length \(g_* w_{i+1}\). This proves the claimed description for
the next round.

\emph{Step 4. Bound the remainder.}
If \(Z=D\) in all \(J\) rounds, the final alternating length is
at most \(K-2JD\le0\). Once \(Z<D\), the next alternating length
is less than \(2g_* w_i\) by the floor in Step 3. Since
\(D\) is a positive multiple of \(g_* w_{i_*}\) and \(i\ge i_*\),
this is at most \(2D\). The alternating length can only decrease.
Thus every subsequent round also has \(Z<D\). In either case the final alternating length
is less than \(2g_* w_{\ell-1}=6g_* B\). After the red requests
depart, the total free length is \(mB+D\). Discard the whole
remaining alternating segment. The other free pieces can be
partitioned into intervals of length \(g_* B\) with total length
at least \(mB+D-6g_* B\).

\emph{Step 5. Use the free intervals for the suffix.}
First pack the suffix alone in a single strip. For the actual
tests of Lemma~\ref{lem:verify}, \(4m\) bands of height \(U+1\)
suffice by the greedy assignment of Proposition~\ref{prop:exact}.
This gives height \(mB+4m\). Here \(4m\le K/(210\ell)\), which
is already enough for the final estimate with the basic tests.
For a sharper estimate, and for
the arbitrary suffix in the statement, apply the load bound
of Buchsbaum et al.~\cite{load}. If the suffix has peak \(K_{\rm test}>0\),
it admits a packing of height
\[
 H\le K_{\rm test}+O(K_{\rm test}^{6/7}B^{1/7})\le mB+O(m^{6/7}B).
\]
The case of an empty suffix is immediate.

Partition this packing by the \emph{bottoms} of its requests
into bands of width \((g_*-1)B\). All requests with bottoms in
one band fit together in a height of \(g_* B\), since the largest
extends at most \(B\) above its bottom. Translate each band as
a whole to a different free interval. The length needed is
\[
 g_* B\left\lceil\frac{H}{(g_*-1)B}\right\rceil
 \le mB+O\big(mB/g_*+m^{6/7}B+g_* B\big)=mB+o(K/\ell).
\]
The last equality uses \(g_*=\ell^2\) and \(2m-1=3^\ell\). This is
at most \(mB+D-6g_* B\) for large \(\ell\). All requests keep fixed
addresses. Finally \(\ell=\Theta(\log K)\), so combining this
upper bound with \eqref{eq:cost} gives the stated order.
\end{proof}

\paragraph{The same limitation for the array.}
The alternative in Appendix~\ref{app:grid} uses \(N=2\ell^2\)
separate red parents of height \(3^\ell B\) and fixed walls.
Their total parent height is \(K/2\). Apply Steps 1--5 to
\emph{each} parent as a separate strip, including its own
share of extra space, as follows. In Step 1 take
\(w_i=3^{\ell-i}B\) and reserve above the entire array \(N\)
separate empty pieces, each of length \(D_0\), the least
multiple of \(g_* w_{i_*}\) at least \(3^\ell B/(2J)\). In Steps 2--4
a parent uses its own original interval and its own extra
piece. These need not touch. All moves use whole pieces of
length \(g_* w_i\), or parts of the still alternating segment
in the original interval. No request spans the intervening
space. This leaves free intervals of length \(g_* B\) with total
length at least \(mB+ND_0-6N g_* B\). Apply Step 5 once to this
collection. We have \(6N g_* B=o(K/\ell)\) and
\[
                        ND_0=\left(\tfrac14+o(1)\right)K/\ell .
\]
Indeed \(3^{\ell}B=K/(2N)\) and the rounding error
per parent is at most \(3^{\ell}B/\ell^3\). Thus
\(ND_0/K=1/(4J)+O(\ell^{-3})=(1/4+o(1))/\ell\).
This leaves enough space. Once the tests and all children
end, only the original walls remain. Finish with the original
column placements. This also covers the smaller scale of
Appendix~\ref{app:constant}. In particular the logarithmic
gap has the correct order for both versions of the array with
ternary divisions.

\clearpage
\section{Smaller maximum height by using rows and columns}\label{app:grid}

We prove Theorem~\ref{th:small}. The key is to put many red
parents side by side, with a persistent request between most
of them. For the proof we need to force these separations even
if the extra space exceeds the height of a parent. We use a
row and column construction inspired by the cut argument
in~\cite[Theorem~47]{jm}. Here both ends of the instance serve
to isolate parents in the middle, where we can place other
requests. The proof below derives the required estimates
directly. The first and last parts will each be divided into
\(2u\) events. Taking account of the vacancies at these events
is the only place where the size of the array enters the
loss per unit of extra height.

\subsection{The requests before and after the middle}

Let \(u\ge1\) be an integer. Form a square array with \(2u\) rows
and \(2u\) columns. Set \(N=2u^2\). There are \(2N\) cells. Choose an
integer \(w_{\rm a}>0\) and use a peak \(K=4N w_{\rm a}\). In the description below
one unit has height \(w_{\rm a}\). We revert to the actual heights when
we fill the middle.

\begin{enumerate}
\item Initially issue \(N\) blocks of height four, \(u\) for
each row. At row event \(i=1,\ldots,2u\) end its \(u\) blocks.
Introduce \(2u\) requests of height one, one for each cell
\((i,j)\) of this row. Call them \emph{walls}. Also introduce
\(u\) red parents of height two. The load stays unchanged
since \(4u=2u+2u\).
\item Immediately after the last row event the \(2N\) walls
and the \(N\) red parents are present. This is the \emph{central
slot}. Keep all walls fixed through the middle. The red parents
are the starting requests for our construction in the middle.
All requests of that construction, except the walls, end by the
end of the middle.
\item After the middle introduce \(2N\)
new requests of height one, \(2u\) for each column. At column
event \(j=1,\ldots,2u\) end the \(2u\) walls of this column and
its \(2u\) new requests. Introduce \(u\) blocks of height four for
each column other than column 1. For column 1 introduce \(u-1\)
blocks of height four and two blocks of height two. All final
blocks last to the end. The load in each of these slots again
equals \(K\).
\end{enumerate}

The extra two short blocks close the two ends of the address
line. We have specified the requests without prescribing
which of them must be neighbors.

\paragraph{A placement at the peak.}
List the cells as \(e_1,\ldots,e_{2N}\) so that \(e_{2i-1},e_{2i}\)
share a row and \(e_{2i},e_{2i+1}\) share a column. Take indices
cyclically, with \(e_{2N},e_1\) in column 1. To obtain this order,
regard each cell as an edge between its row vertex and its column
vertex. The resulting complete bipartite graph is connected and
all degrees are even. It has a closed walk using each edge once,
starting at column 1. Indeed, following unused edges until stuck
brings us back to the starting vertex by parity. As long as
edges remain, start another such walk at a visited vertex with
an unused edge and insert the walk there. This constructs the
required order in polynomial time.

Use one initial block for every row pair in this order. When
it departs, place the first wall, a red parent of height two
and the second wall in the space of four. Every red parent
is now isolated. After the middle, use the two positions of
each departed parent for two units, assigning each to the
column of the neighboring wall in its block. Between consecutive
blocks the four positions consisting of one new unit, the two
adjacent walls and another new unit all have the same column.
They can be replaced by one final block. The two outside pairs
belong to column 1 and give its two shorter blocks.

\newpage
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1.32cm,y=.73cm]
\newcommand{\arraybar}[5]{\draw[draw=#4,fill=#4!9,line width=.55pt]
 (#1,#2) rectangle ++(#3,.83);
 \node[text=#4] at (#1+#3/2,#2+.415){\small #5};}
\arraybar{0}{3.6}{4}{navy}{row 1}
\arraybar{4}{3.6}{4}{navy}{row 2}
\arraybar{0}{2.4}{1}{teal}{\(W_{11}\)}
\arraybar{1}{2.4}{2}{rust}{parent}
\arraybar{3}{2.4}{1}{teal}{\(W_{12}\)}
\arraybar{4}{2.4}{1}{teal}{\(W_{22}\)}
\arraybar{5}{2.4}{2}{rust}{parent}
\arraybar{7}{2.4}{1}{teal}{\(W_{21}\)}
\arraybar{0}{1.2}{1}{teal}{\(W_{11}\)}
\arraybar{1}{1.2}{1}{navy}{\(1\)}
\arraybar{2}{1.2}{1}{navy}{\(2\)}
\arraybar{3}{1.2}{1}{teal}{\(W_{12}\)}
\arraybar{4}{1.2}{1}{teal}{\(W_{22}\)}
\arraybar{5}{1.2}{1}{navy}{\(2\)}
\arraybar{6}{1.2}{1}{navy}{\(1\)}
\arraybar{7}{1.2}{1}{teal}{\(W_{21}\)}
\arraybar{0}{0}{2}{navy}{column 1}
\arraybar{2}{0}{4}{navy}{column 2}
\arraybar{6}{0}{2}{navy}{column 1}
\foreach \y/\lab in {3.6/initial,2.4/central,1.2/after middle,0/final}{
\node[anchor=east,navy] at (-.14,\y+.415){\small \lab};}
\end{tikzpicture}
\caption{The array for \(u=1\). The walls \(W_{ij}\) remain in
their positions throughout the middle. After the middle the
numbers on the new units indicate their columns.}
\label{fig:grid}
\end{figure}

\subsection{How many parents can fail to be isolated?}

\begin{lemma}\label{lem:grid}
In a packing of height \(K+D\), all but at most
\[
              E_{\rm wall}=(64u+10)\lfloor D/w_{\rm a}\rfloor+82
\]
of the \(N\) red parents in the central slot have a wall as
immediate neighbor on both sides in address order.
\end{lemma}

\begin{proof}
\emph{Step 1. Work with unit positions.}
Temporarily ignore the requests strictly inside the middle.
Divide the remaining heights and bottoms by \(w_{\rm a}\) and floor
the bottoms. All heights considered are integers in these
units. The flooring argument preserves feasibility and the
order of simultaneous requests. We now have \(4N+D'\) positions
with \(D'=\lfloor D/w_{\rm a}\rfloor\). Exactly \(D'\) positions are
unused in each row and column slot, as well as in the
initial, central and final slots. We use these positions only
to prove the order of the parents and walls. We do not change
the given packing inside the middle.

\emph{Step 2. Associate walls with blocks.}
Call a wall correct on the left if its position is covered
initially by a block for the wall's row. At most \(D'\) walls
have no initial block at their position. If the wall has row
\(i\) and its initial block has row \(i'\), then \(i'\le i\), since
the block must depart before the wall can start. If \(i'<i\),
the position is unused just after event \(i'\). Indeed, all
initial blocks coexisted, and every intervening arrival lasts
at least to the central slot, when our wall is present. Thus
each wrong row is witnessed by an unused position at one of
the \(2u-1\) intermediate row cuts. The walls have distinct
positions. Including initially unused positions gives at most
\(2uD'\) walls incorrect on the left.

Read the column events backwards. Each final block coexists
with all other final blocks, and every wall and every new
unit present just after the middle persists until its column
event. The same count gives at most \(2uD'\) walls incorrect
on the right. Discard these two kinds of incorrect walls
and any walls covered by a short final block. The latter blocks
cover at most four positions. At most \(F_{\rm wall}=4uD'+4\) walls
have been discarded. We discard the walls only for the count. Their positions stay occupied.

\emph{Step 3. Count the initial blocks with two retained walls.}
An initial block and a final block have at most one retained
wall in their intersection. Its row and column are determined
by these two blocks, and there is only one wall for that cell.
A block of length four meets at most two disjoint final blocks
of length four in a positive number of positions. Meeting three
would require the whole middle block and at least one position
on each side. Thus each initial block contains at most two
retained walls. There are \(N\) initial blocks and at least
\(2N-F_{\rm wall}\) retained walls. Consequently at most \(F_{\rm wall}\) initial
blocks contain fewer than two.

\emph{Step 4. Exclude two adjacent parents away from the exceptions.}
Mark the positions unused initially or finally, all positions
of the two short final blocks, and all positions of initial
blocks with fewer than two retained walls. At most \(2D'+4+4F_{\rm wall}\) positions are marked. Suppose two parents occupy four consecutive
unmarked positions. Their four positions cannot form one
initial block, since such a block would contain two retained
walls. They therefore meet two consecutive initial blocks.
Each has at most two positions free of retained walls. Thus
the four positions are the last two of the first block and
the first two of the second. In these eight positions we must
see two retained walls, the two parents, then two retained walls.

Number these eight positions from \(1\) to \(8\) in order.
The four central positions \(3,4,5,6\) hold parents. Positions
\(1,2\) and \(7,8\) hold the retained walls. The two left walls
are in one initial block, so they lie in
different final blocks. Both are retained, so these final
blocks have length four. Their boundary is between positions
1 and 2 of the eight. Similarly another final boundary is
between positions 7 and 8. The six positions between those
boundaries are covered by whole final blocks of length four.
Indeed, positions 2 and 7 hold retained walls and positions
3 through 6 are unmarked. This is impossible because four
does not divide six. Equivalently, a final block beginning at
position \(2\) would end at \(5\). The next one must start at \(6\)
and would extend across the forced boundary after \(7\).

\emph{Step 5. Count parents.}
Each consecutive pair of touching parents thus covers a
marked position. A position belongs to at most two such pairs.
At most \(4(2D'+4+4F_{\rm wall})\) parents have a touching parent neighbor.
At most \(2D'\) further parents touch a vacant position, and
at most two meet a strip end. Adding these numbers gives
\[
 4(2D'+4+4F_{\rm wall})+2D'+2\le (64u+10)D'+82.
\]
Every other parent has walls next to it in the rounded order,
hence also in the original order.
\end{proof}

\subsection{Using the isolated parents}

The next observation explains how to reuse the earlier proof.
Keep the walls throughout all divisions and the matching tests.
The intervals between consecutive walls, including the two
outer intervals, are separate strips with fixed boundaries.
Make a one-entry list for each isolated red parent in the central
slot and protect both ends of that list. Put all other parents
outside the lists. In the notation of Section~\ref{sec:lists}
this gives \(\Phi_0\le E_{\rm wall}\). These are lists in the original packing,
before the temporary rounding of Lemma~\ref{lem:grid}.

The proof of \eqref{eq:rec} applies in the separate strips.
Indeed, a wall plays exactly the role of a strip boundary.
For either color all the tested intervals still have disjoint
interiors. Their unused lengths still sum to at most \(D\) per
snapshot. A failed test in one strip may allow a request to
be placed in another, but the proof counts all children together
and never prescribes a destination. These facts also apply to
the calculation in Appendix~\ref{app:arity}.

Once \(m\) red children of height \(B\) are removed, the total
available length is \(mB+D\). The gap count in Step 7 of
Section~\ref{sec:lists} identifies at least \(m-\Phi_{\rm last}-D\)
distinct gaps of length exactly \(B\), where \(\Phi_{\rm last}\) is
the final list count \(u_i+3e_i\). Select up to \(m\) such gaps
as rooms, choosing as many as possible. In Lemma~\ref{lem:count}
we can use \(R\le \Phi_{\rm last}+D\). Any further gaps belong to
the outside. This argument also applies if there are no
division rounds, with \(\Phi_{\rm last}=\Phi_0\).

\begin{proof}[Proof of Theorem~\ref{th:small}]
\emph{Step 1. Set the dimensions.}
Use the matching instance before padding in Lemma~\ref{lem:gap}.
Choose the smallest positive integer \(\ell\) for which
\[
 m=\ell^2(3^\ell+1)\ge21M,\qquad
 u=\ell,\quad N=2\ell^2,\quad w_{\rm a}=3^\ell B/2 .
\]
Here \(L=\lceil\log m\rceil\), \(U=210L\), \(B=4U=840L\) as
before, so \(w_{\rm a}\) is integral. Consecutive candidate values of
\(m\) have ratio at most \(4\cdot3=12\). Therefore \(m\le252M\).
The same isolated padding gives a No loss of at least
\(\gamma' m\), where \(\gamma'=\beta/(252(b_0+1))\).

We may ensure \(\ell^2\ge492/\gamma'\) by taking sufficiently
many disjoint copies of the bounded-occurrence formula before
the matching construction. This is a fixed constant factor.
Disjoint copies preserve satisfiability, the occurrence bound
and the guaranteed fraction of violated clauses, since each
copy in the No case loses at least that fraction. Use \(M\)
for the resulting number of clauses.

\emph{Step 2. Fill the middle.}
Each red parent has height \(2w_{\rm a}=3^\ell B\). Starting with the
central slot, use \(\ell\) ordinary rounds from
Section~\ref{sec:table}, with \(a_i=b3^{\ell-i-1}\) for
\(i=0,\ldots,\ell-1\) and \(b=120L\). Initially all \(N\) parents
are red. Each replacement triples the number of requests and
preserves the difference between the two color counts. Hence
there are \(N(3^\ell+1)/2=m\) red children at the end.
Continue the blue children during the test list of
Lemma~\ref{lem:verify}. The test list begins as the final red
children depart. At its end remove the blue children as well.
Only the walls continue to the column part of the array.

The placement of Figure~\ref{fig:grid} has one separate interval
for each initial parent. Within each, the ordinary divisions
give alternating children with red at both ends. The red children
therefore leave \(m\) separate rooms in total. If the matching is
perfect, the tests fit there at the peak. The entire middle fits
in the space prescribed by the array.

\emph{Step 3. Count losses in the No case.}
Take an integral packing of height \(K+D\). Substituting
\(\Phi_0\le E_{\rm wall}\) in \eqref{eq:rec} yields
\[
 \Phi_\ell\le 3^\ell E_{\rm wall}+120\ell D/b .
\]
The term due to the array satisfies
\[
 3^\ell E_{\rm wall}\le
 \frac{2(64\ell+10)D}{B}+82\cdot3^\ell
 \le D+82\cdot3^\ell ,
\]
using \(\ell\le L\). Also \(120\ell/b\le1\). Consequently
\(R\le3D+82\cdot3^\ell\). Lemma~\ref{lem:count} gives
\[
 \gamma' m\le3R+5D\le14D+246\cdot3^\ell
                         \le14D+\gamma' m/2 .
\]
The last step uses \(m\ge\ell^2 3^\ell\) and the chosen lower
bound on \(\ell\). Thus \(D\ge\gamma'm/28\). Since
\(K=4N w_{\rm a}=4\ell^2 3^\ell B\le3360mL\) and \(L\le\log K\), we get
\(D/K\ge\gamma'/(94080\log K)\).

\emph{Step 4. Check the additional restrictions.}
The maximum request height is \(4w_{\rm a}\), so its ratio to the peak
is exactly \(1/N=1/(2\ell^2)\). We have
\(\log K=\Theta(\ell)\), which proves the desired restriction.
The array adds \(O(\ell^2)\) requests, \(O(\ell)\) slots and only
three heights. The ordinary rounds use \(O(N3^\ell)=O(m)\)
requests and \(O(\ell)\) heights. Including the tests, both the
number of requests and the time horizon are \(\Theta(mL)\),
and \(K=4\ell^2 3^\ell B=\Theta(mL)=O(S(\log S)^{p+1})\).
The bound \(O(m^2L)\) after filling still holds because all
slots outside the tests have constant load. Section~\ref{sec:time} applies with the new
gap constant.
\end{proof}

\subsection{Six fixed integer heights}

\begin{proof}[Proof of Theorem~\ref{th:arity} for \(t=0\)]
Use the array with no division rounds. Choose \(u\) minimal
with \(m=2u^2\ge21M\). Consecutive values have ratio at most
four, so \(m\le84M\). Pad as above and let
\(\gamma_0=\beta/(84(b_0+1))\). Set \(U=6\), \(B=24\) and \(w_{\rm a}=12\).
As \(K=4N w_{\rm a}\), this gives \(K=48m\).
There are \(N=m\) red parents of height \(B\). Remove them directly
after the central slot and issue the tests. The array uses
heights \(12,24,48\) and the tests use just \(5,6,7\). Omit the
optional filling. A perfect matching gives a packing at the peak.

For a No packing, Lemma~\ref{lem:grid} gives
\[
 R\le D+E_{\rm wall}\le D+(64u+10)D/12+82\le8uD+82.
\]
Use the first estimate in Lemma~\ref{lem:count}, which holds
also at \(U=6\). Since \(L\ge1\) we get
\[
 \gamma_0 m\le R+4D+64L(4R+D)/5
 \le 53LR+17LD\le441LuD+4346L .
\]
As before, by taking a fixed number of disjoint formula copies
we may ensure \(4346L\le\gamma_0m/2\) since \(L=\lceil\log m\rceil\).
Thus \(D/K\ge\gamma_0/(882\cdot48uL)\).

Choose \(d=C u L\) for a fixed integer \(C>882\cdot48/\gamma_0\)
and use \(\varepsilon=1/d\). By the same threshold test as in
Lemma~\ref{lem:call} one call decides the formula. Here
\(u=O(\sqrt{S(\log S)^p})\) and \(L=O(\log S)\). For every fixed
\(0<\eta<2\) this gives
\[
 d^{2-\eta}
   =O\big(S^{1-\eta/2}(\log S)^{(1+p/2)(2-\eta)}\big)
   =O_\eta(S^{1-\eta/4}) .
\]
The assumed approximation would contradict SH.
\end{proof}

\clearpage
\section{A bound with a fixed number of heights}\label{app:arity}

We prove Theorem~\ref{th:arity} for \(t\ge1\). In this appendix \(t\) is a fixed
positive integer, the number of rounds.
With only \(t\) divisions into three, an initial parent would
produce just \(3^t\) children, a constant. To make the number
of rooms grow faster than the number of initial parents, we
let each division produce \(r\) children, where \(r\) grows with
the input. The number of different heights must remain bounded
even as \(r\) increases. We will form a long
alternating list in each round with a constant number of new
heights. The technical issue is that many replacements now take
place at the same time. A departing head in one interval might
be replaced by a head elsewhere. Two small changes of height
will let us count such exceptions.

\subsection{Parameters and padding}

Use the matching construction of Section~\ref{sec:source} up to
its padding step. Choose the smallest odd integer \(r\ge7\) for which
\[
                m=r^2(r^t+1)\ge21M .
\]
Pad to \(m\) triples as before. If \(r>7\), then
\((r-2)^{t+2}<21M\) and \(r/(r-2)\le9/7\). The case \(r=7\)
is bounded by a constant depending on \(t\). Thus \(m=O_t(M)\)
and in the No case \(q-\nu(T)\ge\gamma_t m\) for a constant
\(\gamma_t>0\), by the same calculation as in Lemma~\ref{lem:gap}.
For an explicit choice put
\(B_t^*=\max\{49(7^t+1),42(9/7)^{t+2}\}\). For \(r=7\) the
first term bounds \(m/M\) since \(M\ge1\). For \(r>7\) use
\(m\le2r^{t+2}<42(9/7)^{t+2}M\). Hence
\(\gamma_t=\beta/(B_t^*(b_0+1))\) works in both cases.
In particular \(\gamma_t\) is fixed before we choose how many
copies of the formula to use.

Take sufficiently many disjoint copies before the matching
reduction, as in Appendix~\ref{app:grid}, to ensure
\(r^2\ge492\cdot7000^t/\gamma_t\). This is a fixed constant
condition for fixed \(t\). Retain \(L,U,B\) from
\eqref{eq:dimensions}, now for this \(m\). Use the array with
\(u=r\), \(N=2r^2\), \(w_{\rm a}=r^tB/2\). Thus the peak is
\(K=4N w_{\rm a}=4r^{t+2}B\le4mB\). In particular \(B=21\cdot40L\).

At the central slot there are \(N\) red parents of height \(2w_{\rm a}\).
At the start of round \(i=0,\ldots,t-1\) there are \(Nr^i\)
parents of height \(Br^{t-i}\). Set \(a_i=(B/21)r^{t-i-1}\).
A parent has height \(21ra_i\), and its children will have
height \(21a_i\). The walls of the array remain throughout.

\subsection{Forcing a long alternating sequence}

The \(r\) children will come from \(J_r=(r-3)/2\) iterations
producing two children each, followed by one division into
three. For example \(r=7\) requires two iterations and a final
triple, as shown in Figure~\ref{fig:modular}.
Divide all heights by \(a_i\). Process red
parents first and blue parents second. Each phase uses the
following counts multiplied by the number of parents of the
color \(c\) being processed. No individual parent is a
prescribed destination. Children of the first phase remain
fixed throughout the second phase.

\paragraph{The first transition.}
Replace a parent of height \(21r\) by one head \(\mathsf H\)
of height \(22\), one terminal \(\mathsf Z\) of height \(41\) and
\(J_r\) waiting requests of height \(42\). Their total height is
\[
  22+41+42J_r=63+21(r-3)=21r.
\]
Relative to a head of height \(21\) and a terminal of height
\(42\), we have moved one unit from the terminal to the head.
This allows us to count terminals by parity and heads by
remainders modulo \(21\). The \(J_r\) waiting requests depart
at different times, one at each ordinary iteration.

\paragraph{Each iteration.}
Remove the head and the request of height \(42\) due in this
iteration. Introduce a single request of height \(64\).
Next perform the following four transitions.
\begin{center}
\begin{tabular}{cll}
\toprule
Step & Departures & Arrivals\\
\midrule
1 & \(64\) & \(30,\ 34\)\\
2 & \(30\) & \(21\) of color \(c\), \ \(9\)\\
3 & \(34\) & \(22\) as the next head, \ \(12\)\\
4 & \(9,\ 12\) & \(21\) of color \(\bar c\)\\
\bottomrule
\end{tabular}
\end{center}
The two colored children stay until at least the end of the round.

\paragraph{The last five transitions.}
Replace the last head and the terminal request by one request
of height \(63\). Use the original four transitions of
Figure~\ref{fig:replace} with parameter \(3\) in the present
units. The three children have colors \(c,\bar c,c\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.36cm,y=.8cm]
\newcommand{\itembar}[5]{\draw[draw=#4,fill=#4!10,thick]
 (#1,#2) rectangle ++(#3,.76);
 \node[text=#4] at (#1+#3/2,#2+.38) {\small #5};}
\itembar{0}{3}{1.1}{navy}{\(\mathsf H\)}
\itembar{1.1}{3}{2}{navy}{\(42\)}
\itembar{3.1}{3}{2}{navy}{\(42\)}
\itembar{5.1}{3}{1.9}{navy}{\(\mathsf Z\)}
\itembar{0}{2}{1}{rust}{\(c\)}
\itembar{1}{2}{1}{teal}{\(\bar c\)}
\itembar{2}{2}{1.1}{navy}{\(\mathsf H\)}
\itembar{3.1}{2}{2}{navy}{\(42\)}
\itembar{5.1}{2}{1.9}{navy}{\(\mathsf Z\)}
\itembar{0}{1}{1}{rust}{\(c\)}
\itembar{1}{1}{1}{teal}{\(\bar c\)}
\itembar{2}{1}{1}{rust}{\(c\)}
\itembar{3}{1}{1}{teal}{\(\bar c\)}
\itembar{4}{1}{1.1}{navy}{\(\mathsf H\)}
\itembar{5.1}{1}{1.9}{navy}{\(\mathsf Z\)}
\foreach \x in {0,2,4,6}{\itembar{\x}{0}{1}{rust}{\(c\)}}
\foreach \x in {1,3,5}{\itembar{\x}{0}{1}{teal}{\(\bar c\)}}
\foreach \i/\lab in {3/start,2/first iteration,1/second iteration,0/end}{
 \node[anchor=east,navy] at (-.12,\i+.38) {\small \lab};}
\end{tikzpicture}
\caption{A feasible replacement for \(r=7\). The small differences
of the head and terminal heights from \(21\) and \(42\) are exaggerated.
In each iteration the head is replaced by a new head. No active
request changes its address.}
\label{fig:modular}
\end{figure}

\subsection{Counting irregular iterations}

Unlike the three-child replacement, this longer operation
need not be forced inside every interval with no empty
space. We will count the exceptional iterations over all
parents of one color at once. This allows the numerical
values in the table to be independent of \(r\).

We first verify the Yes placement. In each parent interval,
place the head first, then the waiting requests in departure
order and finally the terminal request. Replace the first
\(64\) by \(30,34\) in that order. Place the \(21,9\) in the
first interval and \(12,22\) in the second, both from left
to right. The adjacent \(9,12\) can then give the middle
child. The new head is next to the next waiting request,
or next to the terminal if all waiting requests have left. The replacement in Figure~\ref{fig:modular} extends
to any \(J_r\) iterations. It gives the alternating order
\(c,\bar c,\ldots,\bar c,c\) inside every parent in the Yes case. The following lemma is the needed converse.

\begin{lemma}[Loss in the long divisions]\label{lem:long}
Let \(\Phi_0\) be the initial value for the isolated parents
from Appendix~\ref{app:grid}. In an integral packing of
height \(K+D\) the final list count satisfies
\[
 \Phi_t\le (7000r)^t \Phi_0+21t\,7000^t rD/B .
\]
\end{lemma}

\begin{proof}
Fix an arbitrary packing in height \(K+D\). Use the alternating
lists and the quantity \(\Phi_i=u_i+3e_i\) from
Section~\ref{sec:lists}. In round \(i\) divide all lengths
by \(a_i\). Write \(d_0=D/a_i\) and \(Q=\Phi_i+7d_0\).
There are \(d_0\) unused units in the entire strip in each
snapshot. Call a snapshot in a fixed interval tight when
less than one unit is unused there.

\paragraph{Step 1. Find isolated parents.}
As in Lemma~\ref{lem:space} test each red parent in a list
with both blue neighbors in its own list, allowing a strip
edge or a wall on a protected side. At most \(u_i+e_i\le \Phi_i\) red
parents are untested. For a tested parent require tightness
at just the beginning and the end of the red replacement.
Two snapshots exclude at most \(2d_0\) more parents by
disjointness. Each remaining red interval has length in
\([21r,21r+1)\) and ends with exactly \(r\) children, since all
the final heights are \(21\). Its internal gaps and the free
space at its ends total less than one. This conclusion needs
no information about its internal order.

For blue parents trim two entries from exposed sides of the
old lists, and exclude the neighbors of the at most \(2d_0\)
red failures just counted. At most \(u_i+2e_i+4d_0\) blue
parents are missed. Every remaining blue parent is isolated
between the nearest new children of its red neighbors.
Require tightness at the beginning and end of the blue
replacement, losing at most another \(2d_0\). Thus for
each color, with \(n_c\) parents of that color, at most
\(\Phi_i+6d_0\) parents have been missed or excluded. The
intervals tested in one color have disjoint interiors.

\paragraph{Step 2. Fix one terminal in most intervals.}
Work with one color \(c\) and its \(n_c\) parents. In addition
to the start and end of the phase, require tightness just
after the first transition. This excludes at most \(d_0\)
more intervals. At least \(n_c-Q\) remain. Their lengths
belong to \([21r,21r+1)\). At any tight snapshot the occupied
height is an integer greater than \(21r-1\) and less than
\(21r+1\), hence exactly \(21r\).

Immediately after the first transition the only possible
heights are \(22\), \(41\) and \(42\). Since \(r\) is odd, \(21r\)
is odd. Each remaining interval must contain a request of
the only odd height, \(41\). These are the terminals. Giving
one to each such interval accounts for at least \(n_c-Q\) of
the \(n_c\) terminals issued for this phase. At most \(Q\)
intervals can contain an extra one. Keep the intervals with
exactly one terminal and call their parents \emph{controlled}.
There are at least \(n_c-2Q\) controlled parents. Each chosen
terminal stays in its own interval through all \(J_r\)
ordinary iterations. It leaves at the last merge.

\paragraph{Step 3. Count exceptions at a particular iteration.}
Treat the five final transitions as one more iteration. For
each iteration examine six snapshots, one before its merge
and one after each of its five events. Their times are common
to all parents of this color. The total unused space is \(d_0\)
at each snapshot. Thus at most \(6d_0\) controlled intervals
fail tightness at least once. Call the number that pass all
six tests \(b_{\rm pass}\). We have
\[
 b_{\rm pass}\ge n_c-2Q-6d_0 .
\]

Just before the merge in a passing interval, let \(H\) count
heads, \(A_{21}\) count finished children and \(A_{42}\) count
waiting requests. The single terminal contributes \(41\). Thus
\[
 22H+41+21A_{21}+42A_{42}=21r
 \quad\Longrightarrow\quad H-1\equiv0\pmod{21}.
\]
As \(H\) is a nonnegative integer, this implies \(H\ge1\).
It does not by itself imply \(H=1\). Sum the lower bound of
one over the \(b_{\rm pass}\) disjoint intervals. Only \(n_c\)
heads exist. Thus at most
\[
             n_c-b_{\rm pass}\le2Q+6d_0
\]
of these intervals can contain an extra head. Heads outside
them only decrease the number available for this purpose.

After an ordinary merge the terminal stays and the heads
have been replaced by requests of height \(64\). Since
\(64\equiv1\pmod{21}\), the identical calculation bounds the
number of passing intervals with more than one such request
by \(2Q+6d_0\). At the final merge, in an interval with one head, that head and the
unique terminal both leave. There are no waiting requests
left. Equality of occupied height at the two snapshots
then forces precisely one arrival of height \(22+41=63\).

For a controlled parent declare the iteration exceptional
if a tightness test fails, the head is not unique, or the
merged request is not unique. Summing the three bounds
over both colors and \(J_r+1\) iterations, the total number
\(E_{\rm it}\) of exceptional pairs of a parent and an iteration
satisfies
\[
 E_{\rm it}\le 2(J_r+1)\big[6d_0+2(2Q+6d_0)\big]
            \le 22rQ .
\]
Indeed \(2(J_r+1)=r-1\) and \(4Q+18d_0\le22Q\). This argument
allows a parent to be exceptional several times.

\paragraph{Step 4. Determine the order in a successful iteration.}
Consider an ordinary iteration passing all these tests.
Suppose \(x\) requests of height \(42\) depart in this interval.
We know there is one departing head and one incoming \(64\).
Every other request stays. The occupied height is \(21r\)
both before and after the merge. Therefore
\[
         22+42x=64,\qquad x=(64-22)/42=1 .
\]
The two departing requests must be consecutive. Otherwise
each vacancy, even with all the slack of less than one unit,
would have length less than \(43\). The \(64\) can only occupy
their joint gap. Every other gap in the interval has length
less than one.

The four remaining events in the iteration have the following
forced decompositions. The last column lists the remainders
on dividing the target by the two available heights.
\begin{center}
\begin{tabular}{@{}rccc@{}}
\toprule
Target & Available heights & Forced sum & Remainders\\
\midrule
\(64\) & \(30,34\) & \(30+34\) & \(4,30\)\\
\(30\) & \(21,9\)  & \(21+9\)  & \(9,3\)\\
\(34\) & \(22,12\) & \(22+12\) & \(12,10\)\\
\bottomrule
\end{tabular}
\end{center}
In each row a single height cannot fill the target, since
both remainders are nonzero. One of each height already
fills it. The target is exactly the height that must be replaced,
since the snapshots on both sides of each event are tight.
In the last event the only arriving height is \(21\), and
\(9+12=21\). Neither vacancy alone suffices.

Suppose the \(30\) was to the left of the \(34\). Its two
replacements must stay to the left of the \(34\). Likewise
the two replacements of the \(34\) must stay to their right.
The last \(21\) must straddle the vacancies of the \(9\) and
the \(12\), so no continuing request separates them. This
forces the order \(c,\bar c,\mathsf H\). Reflection gives
the only other possibility.

\paragraph{Consecutive successful iterations.}
Orient the address axis so that the first successful ordinary
iteration of a run puts the two children before the new head.
The child immediately behind the head persists. A successful
next merge must use the neighbor ahead of the head. If that
division reverses the order, the new head lies between two
persistent children. It cannot participate in another
successful merge at the next iteration.

Consequently, in a run of \(a\) successful ordinary iterations
the first \(a-1\) produce \(2(a-1)\) consecutive alternating
children in a common direction. We discard the last pair
from the count since the next iteration might fail. The
spaces between retained children have length less than one
and remain bounded by persistent children. Later arrivals
cannot enter them. For a completely successful parent the
final merge with the terminal rules out a reversal also in
the last ordinary iteration. That merge has the same adjacency
argument, now with heights \(22,41,63\). Section~\ref{sec:local}
with unit three forces the final triple \(c,\bar c,c\). Thus
all \(2J_r+3=r\) children alternate and start and end with \(c\)
in either orientation.

\paragraph{Step 5. Bound the total loss.}
For a controlled parent with \(\xi\ge1\) exceptions keep the
alternating sublists of Step~4. There are at most \(\xi+1\)
runs of successful nonfinal iterations. At most \(2\xi\) children are lost in exceptional ordinary
iterations and at most two more in the last iteration of each
successful run. We also omit the final three, whether or not
that final merge was successful. The total loss is at most
\[
                    2\xi+2(\xi+1)+3\le9\xi .
\]
These sublists have at most \(2(\xi+1)\le4\xi\) exposed ends.
A fully successful parent instead contributes all its
children. Combine consecutive fully successful parents
in an old list exactly as in Lemma~\ref{lem:space}. Only
previously protected ends surviving in such a list retain
protection.

At most \(4Q\) parents over both colors are uncontrolled.
Their children need not be identified. We have counted
\(r\) distinct children per controlled interval at the end
of its color phase. The red children persist, and any
internal red gap is too small for a blue arrival. The total
number of children is \(r\) times the number of parents.
Thus at most \(4rQ+9E_{\rm it}\) entries remain outside the lists.
Deleting from the old lists the uncontrolled parents and
the parents with exceptions creates at most \(2(4Q+E_{\rm it})\) new
ends. Adding the retained sublists from the latter parents
contributes at most \(4E_{\rm it}\) further ends. We obtain
\[
 \begin{split}
 \Phi_{i+1}&\le4rQ+9E_{\rm it}+3\big(e_i+8Q+6E_{\rm it}\big)\\
        &\le1000rQ\le7000r(\Phi_i+D/a_i) .
 \end{split}
\]
Here \(E_{\rm it}\le22rQ\) and \(3e_i\le Q\), so the first line is at
most \((4r+25+27\cdot22r)Q\le1000rQ\).

\emph{Step 6. Sum the losses.}
Repeated substitution and \(a_i=(B/21)r^{t-i-1}\) give
\[
 \begin{aligned}
 \Phi_t &\le (7000r)^t \Phi_0+
      \sum_{i=0}^{t-1}(7000r)^{t-i}\frac{D}{a_i}\\
     &=(7000r)^t \Phi_0+\frac{21rD}{B}\sum_{i=0}^{t-1}7000^{t-i}
      \le (7000r)^t \Phi_0+\frac{21t\,7000^t rD}{B}.
 \end{aligned}
\]
\end{proof}

\Needspace{16\baselineskip}
\subsection{From the new divisions to the running time}

The following constants are fixed once \(t\) is fixed. None depends
on \(r\) or on the input formula.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Use in the estimate\\
\midrule
\(\gamma_t\) & Matching loss per triple after padding\\
\(C_t=7000^t(148+21t)\) & Coefficient from the array and the \(t\) rounds\\
\(c_t\) & Positive lower bound on \(rD/K\) in the No case\\
\(A_t>1/c_t\) & Integer multiplier in the choice \(d=A_t r\)\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{th:arity} for \(t\ge1\)]
Each parent gives \((r+1)/2\) children of its own color and
\((r-1)/2\) of the other color. The difference between the red
and blue counts remains \(N\). Thus the last round gives
\(N(r^t+1)/2=m\) red requests, each of height \(B\). As in
Appendix~\ref{app:grid}, use the tests of Lemma~\ref{lem:verify}
in place of those red requests, with all blue requests and
walls fixed. Then end the tests and the blue requests and
complete the column events. In the Yes case the array placement,
the alternating divisions and the perfect matching together
give a packing of height \(K\).

Each round uses at most the following eleven heights, expressed
in that round's units,
\[
               9,\ 12,\ 21,\ 22,\ 30,\ 33,\ 34,\ 41,\ 42,\ 63,\ 64 .
\]
For the count of eleven, the final triple uses
\(63,30,33,21,9,12\) in the current units. The parents
themselves were already present. The array uses three
heights and the tests use three more.
Without any optional filling, there are at most \(11t+6\) heights.
A round takes \(2(1+5J_r+5)=5r-3\) events. It uses \(O(r)\) requests
per parent. Summing over the rounds gives \(O(Nr^t)=O(m)\)
requests, and \(K=O(mL)\). Thus the reduction takes polynomial
time for each fixed \(t\). Although the test list issues
\(\Theta(mL)\) requests, it adds only three different heights.

\paragraph{The No case.}
For an integral No packing of height \(K+D\), apply
Lemmas~\ref{lem:grid} and~\ref{lem:long}. Put
\(C_t=7000^t(148+21t)\). Since \(w_{\rm a}=r^tB/2\), we obtain
\[
\begin{aligned}
 R&\le D+\Phi_t\\
  &\le D+(7000r)^t\big((64r+10)D/w_{\rm a}+82\big)
           +21t\,7000^t rD/B\\
  &\le D+C_t rD/B+82\cdot7000^t r^t .
\end{aligned}
\]
In the last line the denominator \(w_{\rm a}=r^tB/2\) cancels \(r^t\)
and \(2(64r+10)\le148r\). Lemma~\ref{lem:count} and our choice of the minimum formula
size give
\[
 \gamma_t m\le3R+5D
 \le (8+3C_t r/B)D+246\cdot7000^t r^t
 \le (8+3C_t r/B)D+\gamma_t m/2 .
\]
For the rightmost inequality use
\(r^2\ge492\cdot7000^t/\gamma_t\) and \(m\ge r^{t+2}\).
Subtracting the last term and dividing by \(8+3C_t r/B\)
gives \(D\ge \gamma_t m/[2(8+3C_t r/B)]\). Since \(K\le4mB\),
this implies
\[
 \frac D K\ge\frac{\gamma_t}{64B+24C_t r}
             \ge\frac{c_t}{r}
\]
for a constant \(c_t>0\). In the last inequality use
\(B=O_t(\log r)\), which follows from \(m=r^2(r^t+1)\).
Explicitly \(m\le2r^{t+2}\) gives \(B\le840(2+(t+2)\log r)
\le840(t+4)r\). We may take
\(c_t=\gamma_t/(64\cdot840(t+4)+24C_t)\).

\paragraph{Using the power saving.}
Choose \(d=A_t r\) for a fixed integer \(A_t>1/c_t\).
One approximation call with \(\varepsilon=1/d\) would decide
the formula, exactly as in Lemma~\ref{lem:call}.
Since \(r^{t+2}\le m=O_t(S(\log S)^p)\), its assumed running
time exponent satisfies
\[
 d^{t+2-\eta}
   =O_{t,\eta}\big(S^{1-\eta/(t+2)}(\log S)^{p(1-\eta/(t+2))}\big)
   =O_{t,\eta}\big(S^{1-\eta/(2(t+2))}\big).
\]
For example, one round has \(t=1\) and \(r^3\le m\).
An exponent \(d^{3-\eta}\) leads to the power \(1-\eta/3\)
of \(S\) before absorbing logarithms. We allow half of this
saving for the logarithmic factor and retain the other half.

In general the last estimate uses that every fixed power of \(\log S\)
is eventually at most \(S^{\eta/(2(t+2))}\). This contradicts SH
with \(\delta=\eta/(2(t+2))\).
\end{proof}

\clearpage
\section{A smaller peak and a gap for seven fixed heights}
\label{app:constant}

The earlier construction uses three nearly equal heights for
the tests. Allowing a fourth height lets us use a constant room
size even in the logarithmic gap reduction. We check fullness only
at selected times when the combined load reaches its peak.

\begin{theorem}[A smaller peak and seven fixed heights]\label{th:peak}
There is a reduction giving the logarithmic gap and the
maximum height bound of Theorem~\ref{th:small} with
\(K=O(S(\log S)^p)\), where \(p\) is the exponent in the starting
PCP theorem. With all heights in
\(\{9,10,12,13,22,44,88\}\) it is NP-hard to distinguish
\(\OPT(I)=K\) from \(\OPT(I)\ge K+c_0\sqrt K\) for a constant
\(c_0>0\). This fixed-height reduction also has \(K=O(S(\log S)^p)\).
\end{theorem}

\subsection{Four heights for the tests}

Take any integer \(U\ge11\), put \(B=4U\), and use only
\(U-2,U-1,U+1,U+2\). Even the five smallest requests exceed
\(B\), and the three largest have sum less than \(B\). As in
Section~\ref{sec:init}, first establish one request of each
role. The following table gives differences from \(U\). The
roles stay in their previous order \(T^-,T^+,C^+,C^-\).
Each indicated pair is replaced simultaneously.
\begin{center}
\begin{tabular}{@{}clrrrr@{}}
\toprule
Checkpoint & Roles replaced & 1 & 2 & 3 & 4\\
\midrule
1 & all created & \(-2\) & \(-1\) & \(+1\) & \(+2\)\\
2 & 2 and 3 & \(-2\) & \(+2\) & \(-2\) & \(+2\)\\
3 & 1 and 2 & \(-1\) & \(+1\) & \(-2\) & \(+2\)\\
4 & 1 and 2 & \(-2\) & \(+2\) & \(-2\) & \(+2\)\\
\bottomrule
\end{tabular}
\end{center}
In the intended placement the replaced roles are adjacent and
their combined height stays the same. Take row 4 as the normal
heights throughout the remaining tests.

\paragraph{Why initialization works.}
A full room contains exactly four requests. Their four
differences from \(U\) sum to zero. Since the sum is even,
there are zero, two or four odd differences. In each case,
for each magnitude the positive and negative counts agree.
\begin{itemize}
\item With no odd differences, all four belong to
\(\{-2,2\}\). Their sum is zero only with two of each sign.
\item With two odd differences the other two are even.
If the even differences had the same sign, they would add
to \(4\) or \(-4\), whereas the two odd ones add to at most
two in absolute value. Thus the even ones cancel and so
must the odd ones.
\item With four odd differences all belong to \(\{-1,1\}\).
Again exactly two are positive and two negative.
\end{itemize}

Suppose the room is full at all four initial checkpoints.
At checkpoint 1 let \(k\) count the requests of role 1.
The preceding argument gives \(k\) requests of role 4 and
\(2-k\) of each of the other roles. At checkpoint 2 roles
1 and 4 stay and their contributions cancel. Of the \(4-2k\)
remaining requests there must again be \(2-k\) of each new
role, since their differences are opposite. Thus the first
two count vectors are both \((k,2-k,2-k,k)\).

At checkpoint 3 only the continuing roles 3 and 4 have
differences of magnitude two. The sign counts for that
magnitude agree. Hence \(2-k=k\) and \(k=1\). The two remaining
differences are \(-1\) and \(+1\). At checkpoint 4 roles 3 and
4 stay, one each, so the two replacements must again have
opposite differences. They give one request of role 1 and
one of role 2. This proves initialization.

\paragraph{Why two checkpoints per comparison suffice.}
Every compared pair consists of one normally short role of
height \(U-2\) and one normally tall role of height \(U+2\).
The pairs are \((T^-,T^+)\), \((C^+,C^-)\) and
\((T^+,C^+)\). In the comparison of Section~\ref{sec:compare}
let the short role grow and the tall one shrink. If the desired inequality has the
other direction for the short bit \(\alpha\) and tall bit \(\zeta\), use
\[
             \zeta\le\alpha \quad\Longleftrightarrow\quad
             1-\alpha\le1-\zeta .
\]
Complementing both bit lists preserves equality of their
numbers of ones. It does not change the order of the replacements
within a role. These lists determine only the changes of height.

Require a room to be full at the comparison checkpoint and
after change 4. Suppose it contains one request of each role
before change 1. The two unchanged roles together use \(2U\).
At the comparison checkpoint the remaining two requests must
sum to \(2U\). Two short requests use at most \(2U-2\) and two
tall ones at least \(2U+2\). Thus exactly one of each is present.
The same reasoning applies after change 4.

There are four changes in the order tall, short, short, tall.
The comparison checkpoint comes just after change 2. We
still need to justify the counts after changes 1 and 3,
where we do not require fullness.

The new tall request at the comparison checkpoint was already
present just after change 1. At that time the old short request
was still present. Similarly the new short request present
after change 4 was already present just after change 3 together
with the preceding tall request. In each case these two
requests and the two unchanged roles account for four places.
A fifth request is impossible by the choice of \(U\). Hence at
every intermediate checkpoint there is also one of each role. During
each individual change the other three persist. Thus the
rank inequalities \eqref{eq:mon} hold exactly as before.
At changes by class require fullness after each of the two
single-role changes. The other three roles then already have
one request each. The fourth must belong to the changed role.
This proves by induction all hypotheses used to read
the matching in Section~\ref{sec:verification}.

\paragraph{Counting losses.}
At all required checkpoints the total test load is \(mB\),
by equality of the numbers of ones. The number of required
checkpoints is \(4+2\cdot14L+4=28L+8\le36L\). This counts
four initialization slots, two slots for each comparison and
the four class changes. With \(m-R\) rooms and
total test space \(mB+D\), at most \(D\) rooms are underfull
at any one such checkpoint. Therefore
\begin{equation}\label{eq:fourcost}
                        q-\nu(T)\le R+36LD .
\end{equation}
The placement for a perfect matching still works, since adjacent
roles exchange a unit exactly when the two tested bits are one.
All intermediate loads obey the same bound as before.

\paragraph{Exact size of this test list.}
Here initialization issues \(4m+3\cdot2m=10m\) requests.
There is no return to equal heights. The remaining \(56L+4\)
changes issue \(m\) requests each. Thus the list uses
\((56L+14)m\) requests in \(56Lm+12\) slots. There are \(56L+8\)
checkpoints in all. Only \(28L+8\) of them need to be full
in the preceding argument.

\subsection{Two applications of the count}

\begin{proof}[Proof of Theorem~\ref{th:peak}]
\emph{The logarithmic gap.}
Use the array and the divisions of Theorem~\ref{th:small}
with \(U=21\), \(B=84\) and \(b=12\). The array and padding are
unchanged except for the scale \(w_{\rm a}=42\cdot3^\ell\).
By Lemma~\ref{lem:grid} and \eqref{eq:rec},
\[
 \Phi_\ell\le3^\ell E_{\rm wall}+120\ell D/b
 \le (64\ell+10)D/42+82\cdot3^\ell+10\ell D
 \le12\ell D+82\cdot3^\ell .
\]
Thus \(R\le13LD+82\cdot3^\ell\). By \eqref{eq:fourcost} and
the same constant lower bound on \(\ell\) as before,
\[
                 \gamma'm\le49LD+82\cdot3^\ell
                               \le49LD+\gamma'm/2 .
\]
Now \(K=4\ell^2 3^\ell B\le336m\). Consequently
\(D/K\ge\gamma'/(32928L)\) and \(K=O(S(\log S)^p)\).
As \(K\ge 2m\) and \(\log K=\Theta(\ell)\), this is a relative
gap of order at least \(1/\log K\) with largest request
\(K/(2\ell^2)=O(K/\log^2 K)\). This time \(K=\Theta(m)\)
and the unfilled number of requests is \(\Theta(mL)\).
There are \(O(\log K)\) heights. Again one may fill to constant
load with at most \(m\) unit requests per test slot.

\emph{Seven fixed heights.}
Use the array without divisions as in the six-height proof,
this time with \(U=11\), \(B=44\) and \(w_{\rm a}=22\). We use no fillers.
The test heights are \(9,10,12,13\) and the remaining heights
are \(22,44,88\). We have \(K=88m=176u^2\). The lost rooms satisfy
\[
 R\le D+(64u+10)D/22+82\le5uD+82.
\]
Since \(u\le2^{u-1}\) for all positive integers \(u\) by induction,
we have \(L=\lceil\log(2u^2)\rceil\le2u\). Thus \eqref{eq:fourcost}
gives \(\gamma_0m\le77uD+82\). We may take the constant number
of copies large enough that \(82\le\gamma_0m/2\).
It follows that \(D\ge\gamma_0m/(154u)=\gamma_0 u/77\),
so we may take \(c_0=\gamma_0/(77\sqrt{176})\).
Both Yes placements
follow from the array placement and the test construction.
\end{proof}

\subsection{Consequences under the logarithmic hypotheses}

The peak and the accuracy are different parameters. In the
logarithmic gap reduction we choose \(d\) proportional to
\(\log S\). In the seven-height construction the relative
excess is at least a constant times \(1/\sqrt K\). There we can
choose \(d\) proportional to \(\sqrt K\). This distinction determines
which expression takes the place of the formula size in the
exponent.

\begin{corollary}\label{cor:logpeak}
Under \(H_a\) the peak promise in Theorem~\ref{th:peak}, for
either family, admits no deterministic algorithm of running time
\[
                   2^{o(K/(\log K)^{p+a})}\LL^{O(1)}.
\]
For the seven fixed heights there is no deterministic
\((1+\varepsilon)\)-approximation with running time
\[
                2^{o(d^2/(\log d)^{p+a})}\LL^{O(1)}.
\]
The same conclusion holds with \(d^{t+2}\) in place of \(d^2\)
for the \(11t+6\) heights of Theorem~\ref{th:arity} when \(t\ge1\).
\end{corollary}
\begin{proof}
For either peak promise take \(Y=K\). For the seven heights
choose \(d=C u\) for a fixed integer \(C>77\cdot176/\gamma_0\)
and take \(Y=d^2\). For the tradeoff use \(d=A_t r\) as in
Appendix~\ref{app:arity} and \(Y=d^{t+2}\). For the two approximation bounds, these choices
separate the cases by the threshold test of
Lemma~\ref{lem:call}. In all cases \(Y=O(S(\log S)^p)\).
For \(Y>\sqrt S\) we have \(\log Y>(\log S)/2\), hence
\(Y/(\log Y)^{p+a}=O(S/(\log S)^a)\). For \(2\le Y\le\sqrt S\)
the fraction is at most \(\sqrt S\), which satisfies the same
bound. An exponent little-\(o\) of the fraction therefore
becomes \(o(S/(\log S)^a)\), by treating any fixed finite range
of \(Y\) separately. For fixed \(t\) replacing \(\log Y\) by
\(\log d\) in the approximation bounds costs only a constant
factor. This contradicts \(H_a\).
\end{proof}

\paragraph{Comparison with six fixed heights.}
For the six heights of Appendix~\ref{app:grid} the same argument
excludes, under \(H_a\), the running time
\[
              2^{o(d^2/(\log d)^{p+a+2})}\LL^{O(1)} .
\]
Indeed, there we choose \(d=C u L\) and \(2u^2=m\). Hence
\(d^2=O(S(\log S)^{p+2})\). Use \(Y=d^2\) in the proof above
and replace \(p\) by \(p+2\). Both extra logarithms arise from
squaring the factor \(L\) in the choice of accuracy. The
seven-height construction avoids that factor by using the
number of lost rooms only once in \eqref{eq:fourcost}.

\clearpage
\section{Finite verification}\label{app:checks}

The proofs are analytic. The supplementary archive includes
the programs, the expected text output, instructions for
reproducing the results and a guide to checking the proofs by
hand. The companion program
\texttt{DSA-Checks-3012.py} checks small cases to help detect
errors in the construction. Run it with Python 3.10 or later
with assertions enabled. It requires only the standard library.

\paragraph{Testing both implications.}
Take all subsets of \(\{0,1\}^3\) with two, three or four triples
in which both values occur in each coordinate. There are 100
lists in lexicographic order. Direct enumeration gives 82 with
a perfect matching, 18 without and 88 perfect matchings in total.
For each of the 88 witnesses the program checks the multiset
of lifetimes and heights against the one generated without the
witness. A sweep through all events checks disjointness of the
fixed address intervals of active requests and the peak bound.

For the converse, the program discards every role and rank label
and works with the intervals and heights alone. For the padded
DSA instance it enumerates all possible placements during the
prefix at height \(K\). At every event newly arriving requests
must tile the vacated intervals, because the total load equals
\(K\). Every terminal layout puts the blue requests at the
intended addresses. For the suffix it enumerates possible
histories of a single room under the load constraint alone.
Every room must contain four requests at every slot, since
there are \(4m\) in total and five cannot fit. The program enumerates the first four slots using only heights
and expiration times. It checks that every possible room then
has exactly one departure at each of the next four events.
Each of those events must put one new request in every room.
The choices of these four arrivals form the starts of the
histories. From there, when one or more requests depart, try
every replacement from the starts at that time that respects
capacity. Finally test whether some histories partition the set
of requests starting after the first four slots. This is
an exact cover test. The first four slots can be supplied independently by the
initial placement in Section~\ref{sec:init}. At those slots
the \(m\) requests of a batch are interchangeable. Failure excludes even a solution with just
a load constraint in each room. For all 100 lists the answer
agrees with direct matching enumeration, both with the padded
DSA construction and with the unpadded capacity-\(24\) construction.

\paragraph{Checking individual steps.}
The program checks 1,287 final placements in the local division
with integer scaling factors \(1\) to \(9\) and unused space less
than one scaled unit. It checks 1,904 patterns of list ends
and failures, and all directions of the initial head moves
through 63 children. For each number of ranks from 2 to 129 it
allows arbitrary increasing and decreasing changes between bit
tests. The intersection of forward and backward possibilities
contains exactly the equal rank pairs. Additional checks include
larger prescribed matchings, the numerical bounds through 150
levels and the modular counts and orientations in
Appendix~\ref{app:arity} for 13 odd values of \(r\).

\Needspace{18\baselineskip}
\paragraph{Extra space and the array.}
For a two-by-two array the program works in units of the wall
height. For zero through three extra units it enumerates
compatible initial, central and final placements, recording
the wall positions and which initial block covers each one.
It checks the bound on incorrect rows. A separate enumeration
verifies the eight-position argument of Lemma~\ref{lem:grid}
on 1,029 possible local patterns of long final blocks and
retained walls. The program also checks 45,908 numerical
cases of \eqref{eq:recovery}, including positive \(D\).

Finally it constructs complete Yes placements with both sides
of the array, the ordinary or longer divisions when used, and
the matching tests. These include the six and seven fixed
heights. It checks the initialization of Appendix~\ref{app:constant}
by enumerating possible counts and verifies all 88 small
matching witnesses again with the four test heights.

\paragraph{Additional checks.}
Run \texttt{extended\_checks.py} from the same directory. With
two variables there are four possible signed literals and
\(\binom{6}{3}=20\) multisets of three literals. Taking one,
two or three such clauses, with repetition and disregarding
their order, gives \(20+210+1540=1770\) formulas. Enumeration
of the four assignments and a search for a perfect matching
in the unpadded construction agree on all of them. There are
\(1704\) Yes and \(66\) No instances. This checks the conversion
of clauses to triples independently of any PCP reduction.

For \(q=3\), a seeded sample contains \(150\) distinct lists of
three to five triples covering every value in every coordinate.
Of these \(68\) have a perfect matching and \(82\) do not.
There are \(69\) matching witnesses. Both the three-height
and the four-height tests agree with the matching search
on every list. The four-height search starts from all possible
room contents at its fourth checkpoint, keeping the lifetimes
and heights of the survivors. The program also checks the
per-slot deficit and several numerical inequalities in the
appendices. The sample is reproducible and is not exhaustive.

The finite checks do not establish the asymptotic statements
or the complexity assumptions.


\clearpage
\begin{thebibliography}{99}

\bibitem{stock}
A. L. Buchsbaum, A. Efrat, S. Jain, S. Venkatasubramanian and K. Yi.
\emph{Restricted strip covering and the sensor cover problem}.
Preprint, arXiv:cs/0605102 (2006). Appendix~A contains
L. Stockmeyer's proof for dynamic storage allocation.
\doi{10.48550/arXiv.cs/0605102}.

\bibitem{load}
A. L. Buchsbaum, H. Karloff, C. Kenyon, N. Reingold and M. Thorup.
OPT versus LOAD in dynamic storage allocation.
\emph{SIAM Journal on Computing} 33(3), 632--646 (2004).
\doi{10.1137/S0097539703423941}.

\bibitem{satfast}
Claude, Anthropic.
\emph{A \(2^{o(n)}\) time algorithm for 3-SAT}.
Preprint, 26 October 2026.
\href{https://hexagonmath.org/pdf/2610.00577}{Hexagon 2610.00577v1}.

\bibitem{dinur}
I. Dinur.
The PCP theorem by gap amplification.
\emph{Journal of the ACM} 54(3), 12 (2007).
\doi{10.1145/1236457.1236459}.

\bibitem{ip}
R. Impagliazzo and R. Paturi.
On the complexity of \(k\)-SAT.
\emph{Journal of Computer and System Sciences} 62(2), 367--375 (2001).
\doi{10.1006/jcss.2000.1727}.

\bibitem{jq}
K. Jansen.
\emph{A quasipolynomial-time approximation scheme for offline
dynamic storage allocation}. Preprint, 17 December 2026.
\href{https://hexagonmath.org/pdf/2612.03535v1}{Hexagon 2612.03535v1}.

\bibitem{jm}
K. Jansen and T. M\"omke.
\emph{Offline dynamic storage allocation: an EPTAS, bounds
for small requests and faster searches}. Preprint, 29 December 2026.
\href{https://hexagonmath.org/pdf/2612.11505v1}{Hexagon 2612.11505v1}.

\bibitem{kann}
V. Kann.
Maximum bounded 3-dimensional matching is MAX SNP-complete.
\emph{Information Processing Letters} 37(1), 27--35 (1991).
\doi{10.1016/0020-0190(91)90246-E}.

\bibitem{kkw}
D. Kar, A. Khan and A. Wiese.
Approximation algorithms for Round-UFP and Round-SAP.
In \emph{ESA 2022}, LIPIcs 244, 71:1--71:19 (2022).
\doi{10.4230/LIPIcs.ESA.2022.71}.

\bibitem{man}
P. Manurangsi.
Almost-polynomial ratio ETH-hardness of approximating densest
\(k\)-subgraph. In \emph{STOC 2017}, 954--961 (2017).
\doi{10.1145/3055399.3055412}.

\bibitem{mit}
MIT Hardness Group, J. Brunner, E. D. Demaine, F. Frei, T. Gomez,
M. Hecher, J. Li and J. Lynch.
\emph{ETH is Dead, Long Live SH}. Preprint, arXiv:2611.02650 (2026).
\doi{10.48550/arXiv.2611.02650}.

\bibitem{pet}
E. Petrank.
The hardness of approximation: Gap location.
\emph{Computational Complexity} 4(2), 133--157 (1994).
\doi{10.1007/BF01202286}.

\bibitem{raman}
R. Raman.
\emph{An EPTAS for dynamic storage allocation}.
Preprint, 26 December 2026.
\href{https://hexagonmath.org/pdf/2612.08190}{Hexagon 2612.08190}.

\bibitem{sh}
R. E. Stearns and H. B. Hunt III.
Power indices and easier hard problems.
\emph{Mathematical Systems Theory} 23, 209--225 (1990).
\doi{10.1007/BF02090776}.

\end{thebibliography}
\end{document}